\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,newpxtext,newpxmath,microtype}
\usepackage{xcolor,fancyhdr,enumitem,mathtools}
\definecolor{ink}{RGB}{25,65,86}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Diagonal quadrics in four variables}]{hyperref}
\setlist{nosep,leftmargin=*}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}\newcommand{\one}{\mathbf 1}
\newcommand{\OO}{\mathcal O}
\newcommand{\vp}{v_p}

\newcommand{\whZ}{\widehat{\mathbb Z}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\disc}{\mathfrak d}
\newcommand{\wgt}{\mathcal W}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\Nm}{\mathrm{N}}

\newcommand{\fraka}{\mathfrak a}
\begin{document}
\thispagestyle{plain}
\vspace{9pt}
{\centering\LARGE\bfseries Density and partition regularity of\\[3pt]
diagonal quadrics in three and four variables\par}
\vspace{5pt}
\noindent
A set of positive density can avoid every nonconstant solution of
$x^2+y^2=2z^2$. What changes if we replace the two copies of $z$ by
independent variables? A short divisor argument already gives the
correct number of solutions of $x^2+y^2=z^2+w^2$ in every dense set.
We give both proofs, then propose a classification for arbitrary
nonzero rational coefficients in four variables.

\section{Statements and reductions}
Clear denominators and write
\[
Q(\mathbf x)=\sum_{i=1}^4 c_i x_i^2,\qquad c_i\in\Z\setminus\{0\},
\qquad \disc=\prod_{i=1}^4 c_i,\qquad
\sigma=\one_{\disc\in(\Q^\times)^2},\qquad
\wgt(N)=N^2(\log N)^\sigma .
\]
The square class is independent of the common scaling.
Throughout, density refers to upper asymptotic density in the positive
integers. We require all four entries of a solution to be distinct.

\begin{thm}\label{th:class}
The following criteria hold for $Q=0$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Every set of positive density contains a solution if and only if
$\sum_{i=1}^4c_i=0$.
\item Every finite colouring admits a monochromatic solution if and
only if $\sum_{i\in I}c_i=0$ for some nonempty $I\subseteq[4]$.
\end{enumerate}
In each affirmative case, the finite statement on $[N]$ gives
$\gg\wgt(N)$ solutions for sufficiently large $N$, with constants
depending on the coefficients and the density or number of colours.
\end{thm}

For necessity in (i), take $1\bmod p$ for a prime $p$ not dividing the
nonzero sum. For (ii), if no nonempty subsum vanishes, choose $p$ larger
than $\sum_i|c_i|$ and colour $n$ by $n/p^{\vp(n)}\bmod p$.
In a monochromatic solution divide by $p^{2\min_i\vp(x_i)}$ and reduce
modulo $p$. The coefficients at the minimum valuation must sum to zero,
a contradiction.

For five or more variables the partition criterion is due to
Chow, Lindqvist and Prendiville \cite[Thm.~1.3]{CLP}. In three variables,
zero total sum no longer suffices for density regularity.

\begin{thm}\label{th:three}
There is a set $A\subseteq\N$ of positive natural density such that
$x,y,z\in A$ and $x^2+y^2=2z^2$ imply $x=y=z$.
Equivalently, $\{n^2:n\in A\}$ has positive relative density among the
squares and contains no nonconstant three-term arithmetic progression.
\end{thm}

The construction uses the prime-factor counts of Gyarmati and Ruzsa
\cite{GR} at several cutoffs. It gives a proposed negative answer to
their density question and to Problem~C of Chapman, Chow and Holdridge
\cite{CCH}. It would answer O'Bryant's existence question \cite{OB}
in the affirmative.
It concerns density alone. The complement of $A$ is unrestricted.

\newpage
\subsection{A stronger counting statement}
We use the asymmetric approach of Prendiville \cite[\S2.1]{P} and the rotation
idea of Green and Peluse \cite[Prop.~1.2]{GP}. The following stronger
statement deals simultaneously with a cancelling pair, a cancelling
triple and cancellation of all four coefficients.

\begin{thm}\label{th:main}
Fix a nonempty $I\subseteq[4]$ with $\sum_{i\in I}c_i=0$.
Let $r\ge1$, $s\ge0$ and $\delta>0$ be fixed.
Given an $r$-colouring of $[N]$ and sets $A_1,\ldots,A_s\subseteq[N]$
of size at least $\delta N$, there is one colour class $C$ such that
for every $A\in\{C,A_1,\ldots,A_s\}$ there are
$\gg_{Q,r,s,\delta}\wgt(N)$ solutions with pairwise distinct entries satisfying
\[
x_i\in A\quad(i\in I),\qquad x_i\in C\quad(i\notin I).
\]
This holds for all sufficiently large $N$.
\end{thm}

For (i) take $I=[4]$, $r=s=1$ and use the dense target on a sequence
of initial intervals of positive relative density. For (ii) take $s=0$.
The theorem only concerns equations with four genuine variables.
A zero coefficient would leave a different problem in fewer variables.

\paragraph{Examples.}
With $x^2+y^2+z^2=3w^2$ all four coefficients cancel. We can take
all four entries in any one dense set, with order $N^2$ solutions.
For $x^2+y^2+z^2=w^2$ take $I=\{3,4\}$. The theorem allows us to
specify a dense set for $z,w$ and puts $x,y$ in the chosen colour.
Choosing the colour itself as the target gives a monochromatic solution.

For $x^2+2y^2=3z^2+5w^2$ the only cancellation is the triple
$1+2-3=0$. The theorem puts $x,y,z$ in any one of the prescribed
dense sets and $w$ in the chosen colour, and gives order $N^2$.
For $x^2+z^2=y^2+4w^2$ one can instead prescribe the dense set
for $x,y$ and find $z,w$ in the chosen colour. The determinant is
$4$ and the order is $N^2\log N$. Neither equation is density regular.

\paragraph{Where the logarithm comes from.}
In the equal-sums example, the equation says that two products
$(x-z)(x+z)$ and $(w-y)(w+y)$ coincide. In general a rational zero
and a square determinant allow us to make a rational linear change
of coordinates to an equation $ab=cd$. Rectangles with different
aspect ratios then contribute on the order of $\log N$ comparable
terms. When the determinant is a nonsquare, we will use a single
box instead. The upper bounds will reflect the same distinction
through a prime sum.

\paragraph{Guide to the proof.}
Sections~\ref{sec:easy}--\ref{sec:circle} can be read independently.
They prove the equal-sums case, the counterexample and a first
colouring result for $x^2+y^2+z^2=w^2$.
Sections~\ref{sec:spin}--\ref{sec:end} deduce the general result from
one approximation statement, Proposition~\ref{pr:bridge}. For that
deduction all the structured information about an integer $n$ consists
of its size, its residues and ordinary phases $\beta n^2\bmod1$.

The proof of the approximation statement has two parts.
Sections~\ref{sec:binary}--\ref{sec:rot} prove a $U^3$ estimate by
counting lattice points, sieving and applying Cauchy--Schwarz.
Sections~\ref{sec:approx}--\ref{sec:nil} use two results from higher-order
Fourier analysis, the interval $U^3$ inverse theorem and the one-parameter
quantitative Leibman theorem. We state the precise inputs in coordinates.
All limits in the argument are ordinary sequential limits.

\newpage
\section{Equal sums of two squares}\label{sec:easy}

\begin{prop}\label{pr:easy}
Let $A\subseteq[N]$ have size at least $\delta N$. For $N$ sufficiently
large in terms of $\delta$ there are $\gg\delta^4 N^2\log N$ solutions of
\[
x^2+y^2=z^2+w^2,\qquad x,y,z,w\in A
\]
with all four entries distinct. There are $O(N^2\log N)$ solutions
even in $[N]$.
\end{prop}

\begin{proof}
Let $r(m)$ count pairs $(x,z)\in A^2$ with $x^2-z^2=m$.
We want a lower bound for $\sum_{m\ne0}r(m)^2$.
Cauchy--Schwarz against the constant function would give only $N^2$
up to a constant. Instead test $r$ against
\[
D(m)=\sum_{\substack{d\le N\\d\mid m}}1 .
\]
The point is that squares occupy few residue classes.

For odd squarefree $d$, squares occupy exactly
$R(d)=\prod_{p\mid d}\frac{p+1}{2}$ classes modulo $d$, by the Chinese
remainder theorem. Cauchy--Schwarz applied to the sizes of the
fibres of $x\mapsto x^2\bmod d$ gives at least $|A|^2/R(d)$
pairs with $d\mid x^2-z^2$. Subtracting the diagonal $x=z$ gives
\[
\sum_{m\ne0}r(m)D(m)\ge
|A|^2\sum_{\substack{d\le N\\d\ {\rm odd,\ squarefree}}}
\frac{1}{R(d)}-N|A|\gg\delta^2 N^2(\log N)^2 .
\]
Here is a proof of the last estimate using just harmonic sums.
Put $f(d)=1/R(d)$ on the indicated integers and zero elsewhere.
Define a nonnegative multiplicative function $g$ by
$g(p)=2/p-f(p)$ and $g(p^a)=(a+1)/p^a$ for $a\ge2$.
Then $\sum g(n)<\infty$, since the Euler factors for odd $p$ are
$1+O(p^{-2})$. Checking prime powers gives
$\tau(n)/n\le\sum_{d\mid n}f(d)g(n/d)$, where $\tau$ counts divisors.
Hence
\[
\left(\sum_{a\le\sqrt N}\frac1a\right)^2
\le\sum_{n\le N}\frac{\tau(n)}n
\le\left(\sum_{d\le N}f(d)\right)\left(\sum_{b\ge1}g(b)\right).
\]

For the cost of this test, write $d=ha,e=hb$ with $h=(d,e)$. Then
\[
\sum_{0<|m|\le N^2} D(m)^2
\le 2N^2\sum_{d,e\le N}\frac1{\operatorname{lcm}(d,e)}
\le 2N^2\sum_{h,a,b\le N}\frac1{hab}
\ll N^2(\log N)^3 .
\]
Cauchy--Schwarz now gives $\sum_{m\ne0} r(m)^2\gg\delta^4N^2\log N$.
Only $O(N^2)$ solutions have a repeated entry. An equality across
the two sides forces another, and an equality within a side leaves
at most two entries to choose freely.

For the upper bound, factor both differences of squares.
Apart from $m=0$ and the choice of sign we need only count
$ab=cd$ with $a,b,c,d\in[2N]$. Write $a=hu,c=hv$ with $(u,v)=1$.
Then $b=kv,d=ku$ and $h,k\le 2N/\max(u,v)$. Summing the square
of this bound over $u,v$ gives $O(N^2\log N)$.
\end{proof}

The logarithm is what allows us to discard the repetitions. For a
general diagonal equation the two representation functions in this
argument can be different. A lower bound on each of their norms alone
says little about their inner product.

\newpage
\section{Three squares in progression}\label{sec:three}

We prove Theorem~\ref{th:three}. The example $1^2+7^2=2\cdot5^2$
suggests looking for primes $7\bmod 8$ at the ends and primes
$5\bmod 8$ in the middle. Write a nonconstant solution as
\[
(x,y,z)=d(u,v,w),\qquad (u,v,w)=1,\qquad H=\max(u,v,w).
\]
The difficulty is that $d$ can be arbitrarily large even for one
fixed primitive triple. We will use a statistic at the scale of $H$
whose differences cancel $d$.

\subsection{A set on which all the tests hold}
For $j\ge1$ put $Y_j=\exp(\exp(j^2))$ and
\[
D_j(n)=\sum_{\substack{p\le Y_j\\ p\equiv5\ (8)}}\one_{p\mid n}
-\sum_{\substack{p\le Y_j\\ p\equiv7\ (8)}}\one_{p\mid n}.
\]
We use the standard estimate
\begin{equation}\label{eq:mer8}
\sum_{\substack{p\le T\\p\equiv a\ (8)}}\frac1p
=\tfrac14\log\log T+O(1)\qquad(a\ {\rm odd},\ T\ge 2).
\end{equation}
A short derivation is given at the end of this section.
Gyarmati and Ruzsa \cite{GR} used a difference of prime-factor
counts of this kind, with multiplicity. We make the following
two restrictions on $n$.
\begin{enumerate}[label=(\roman*)]
\item $p^2\nmid n$ for every $p\equiv5,7\bmod8$.
\item $|D_j(n)|\le j^2/200$ for every $j\ge J$.
\end{enumerate}
Write $G$ for the set that remains. For large fixed $J$ it has
natural density greater than $1/2$, and it has a density in every
fixed residue class.

Indeed (i) costs at most $\sum_{n\ge5}n^{-2}\le1/4$ in proportion,
uniformly on initial intervals. For (ii), on $[N]$ with $N\ge16$
first count only primes up to $T=\min(Y_j,N^{1/4})$. At most four primes counted by $D_j(n)$
are omitted, since any omitted prime exceeds $N^{1/4}$. With
$\epsilon_p$ denoting the signs in $D_j$, zero in other classes,
\[
\E_{n\le N}\left|\sum_{p\le T}\epsilon_p
(\one_{p\mid n}-1/p)\right|^2
\ll\sum_{p\le T}1/p+T^2/N\ll j^2 .
\]
Each off-diagonal term is $O(1/N)$ by counting multiples of $pq$.
The centring term $\sum_{p\le T}\epsilon_p/p$ is bounded by
\eqref{eq:mer8}. Chebyshev's inequality thus bounds the loss at
index $j$ by $O(j^{-2})$, also for $N<16$ by enlarging the constant.
The total loss in (ii) is $O(1/J)$. Finite truncations of both
lists are periodic. Their tails have uniformly small upper density,
which proves the density assertions, also after intersection with
any fixed progression.

\subsection{What a surviving triple must look like}
Suppose $du,dv,dw\in G$. The primitive triple is odd by reduction
modulo $4$ and pairwise coprime since any odd prime dividing two
entries divides the third. Neither $u$ nor $v$ has a factor
$5\bmod8$, since $2$ would be a square modulo that prime.
Likewise $w$ has no factor $7\bmod8$, since $-1$ would be a square.
Condition (i) ensures that no counted prime of $d$ divides $uvw$.
Consequently
\[
D_j(dw)-D_j(du)
=\#\{p\le Y_j:p\equiv5\ (8),\ p\mid w\}
+\#\{p\le Y_j:p\equiv7\ (8),\ p\mid u\}
\le j^2/100
\]
for $j\ge J$, and the same holds for $v$.

Let $M\le H<2M$, with $M$ a large power of two, and set
$L=\log\log M$, $j=\lceil\sqrt L\rceil$. Then $Y_j\ge M$ and
$j^2=(1+o(1))L$. For large $M$ at most $L/25$ primes $p\le M$
satisfy either of the conditions
\begin{equation}\label{eq:events}
p\equiv5\pmod8,\ p\mid w,\qquad\text{or}\qquad
p\equiv7\pmod8,\ p\mid uv .
\end{equation}
This conclusion holds if even one dilation belongs to $G^3$.

The legs $(u+v)/2,|u-v|/2$ and hypotenuse $w$ form a primitive
Pythagorean triple. If its odd leg is $a$ and its even leg $b$,
the two coprime integers $(w+a)/2,(w-a)/2$ multiply to $(b/2)^2$,
so both are squares. Thus up to exchanging $u,v$,
\[
u=m^2-n^2+2mn,\qquad v=|m^2-n^2-2mn|,\qquad w=m^2+n^2
\]
with $1\le n<m\le\sqrt{2M}$. In the $(m,n)$ plane modulo $p$,
the event \eqref{eq:events} consists of two lines for $p\equiv5$
and four lines for $p\equiv7$. The slopes $m/n$ in the latter case
are $\pm1\pm\sqrt2$, all distinct. Its density $g_p$ is therefore
$2/p+O(p^{-2})$, $4/p+O(p^{-2})$ or zero, respectively.
By \eqref{eq:mer8},
\[
\sum_{p\le Z}g_p=\tfrac32\log\log Z+O(1).
\]

\subsection{A short sieve and the final deletion}
We show that just $O(M/(\log M)^{6/5})$ pairs in this box can
pass the test. The important point is to save a power greater than
one, so the losses over the dyadic heights will be summable.

Let $K$ be the least even integer at least $100L$ and put
$Z=M^{1/(10K)}$, so $\log\log Z=(1+o(1))L$. Let $I_p$ indicate
\eqref{eq:events} on the parameter box and take $t=1/10$.
The number of pairs with at most $L/25$ hits is bounded by
\[
t^{-L/25}\sum_{m,n\le\sqrt{2M}}
\prod_{p\le Z}\big(1-(1-t)I_p\big).
\]
Truncate the expansion after terms of degree $K$ to get an upper
bound. In fact for $0\le a_i\le1$ the successive derivatives of
$\prod_i(1-sa_i)$ have alternating signs on $[0,1]$, so Taylor's
formula at zero gives this bound and bounds the error by the next
absolute term.

Each subset in the truncation has prime product $d\le M^{1/10}$.
By the Chinese remainder theorem its contribution before its scalar
coefficient is
\[
\lfloor\sqrt{2M}\rfloor^2\prod_{p\mid d}g_p+O(d\sqrt M)
\]
by tiling with squares of side $d$. There are at most $M^{1/10}$
different $d$, so the total boundary error is $O(M^{7/10})$.
For the main term undo the truncation with $g_p$ in place of $I_p$.
The error in the normalised product is at most
\[
\frac{(\sum_{p\le Z}g_p)^{K+1}}{(K+1)!}
\le \left(\frac{3eL}{K+1}\right)^{K+1}\le e^{-10L}.
\]
The full product is at most $\exp(-(1.35+o(1))L)$.
Since $1.35-(\log 10)/25>6/5$, this gives the claimed estimate.

For every surviving primitive triple of height $H\ge H_0$ delete
from $G$ all multiples of $H$. This removes at least one coordinate
of every dilation. Since there are at most $N/H$ such multiples in
$[N]$, the total proportion lost is
\[
\ll\sum_{2^k\ge H_0} k^{-6/5}=o_{H_0\to\infty}(1)
\]
for $H_0$ a large power of two. Again the tail bound preserves
existence of density in every residue class. Take $H_0$ so large
that density greater than $1/3$ remains. For a prime $q>H_0$
some nonzero class modulo $q$ now has positive density in the
remaining set. Let $A$ be this intersection. In any surviving
nonconstant triple we have $q\nmid d$ and $u,v,w<q$. Thus
$u\equiv v\equiv w\bmod q$ forces equality. This proves
Theorem~\ref{th:three}. \hfill$\square$

\paragraph{The prime estimate modulo eight.}
For completeness, the three nonprincipal characters modulo $8$
have signs $(+,-,+,-)$, $(+,-,-,+)$ and $(+,+,-,-)$ on $1,3,5,7$.
Grouping the series $\sum\chi(n)/n$ in blocks of eight gives a
positive limit in each case, by convexity of $1/x$ for the middle
pattern. Bounded partial sums of $\chi$ give continuity as $s\downarrow1$.
Taking logarithms of the Euler products at $s=1+1/\log T$ gives
$\sum_p\chi(p)p^{-s}=O(1)$ for these characters and
$\log\log T+O(1)$ for the principal one, by the integral test for
$\zeta(s)$. Replacing $p^{-s}$ by $\one_{p\le T}/p$ costs $O(1)$.
Indeed $\sum_{p\le x}\log p\ll x$ follows by bounding the product
of primes between $n$ and $2n$ by $\binom{2n}n\le4^n$ and summing
dyadically. Thus $\sum_{p\le T}(\log p)/p\ll\log T$ and
$\sum_{p>T}p^{-s}\ll\sum_{j\ge0}(2^jT)^{1-s}/\log(2^jT)\ll1$.
Character orthogonality gives \eqref{eq:mer8}.

\section{A first colouring argument on the circle}\label{sec:circle}
Before considering arbitrary colourings, suppose the colour of $n$
is determined by which of finitely many intervals contains
$\alpha n^2\bmod1$, where $\alpha$ is irrational. Write
$\T=\R/\Z$, with uniform probability measure.

\begin{prop}\label{pr:circle}
One colour $C$ has the following property. For every interval
$J\subseteq\T$ of positive length there are $\gg_{\alpha,J,C} N^2$
solutions with distinct entries in $[N]$ to
\[
x^2+y^2+z^2=w^2,\qquad x,y\in C,\qquad
\alpha z^2,\alpha w^2\bmod1\in J .
\]
In particular we can take all four entries in $C$.
\end{prop}

\begin{proof}
Choose $C$ whose defining interval contains $(0,\eta)$ for some
$\eta>0$. The only constraint we expect on the four phases is
\[
h_w=h_z+h_x+h_y\quad\text{in }\T .
\]
If $0<h_x,h_y<\epsilon$ in circle representatives
and $h_z$ is in the middle half of $J$, then $h_w$ also lies in $J$
provided $\epsilon<\min(\eta,|J|/8)$. The choice
of colour precedes the choice of $J$.

To justify this calculation, take Gaussian integers $u,v$ and set
\begin{equation}\label{eq:toy}
x+iy=2\bar u v,\qquad z=|u|^2-|v|^2,\qquad w=|u|^2+|v|^2 .
\end{equation}
The equation holds identically. Use a small fixed box for
$(u,v)/\sqrt N$ around $(1/2,(1+2i)/20)$. At the centre,
$(x,y,z,w)/N=(1/20,1/10,19/80,21/80)$, so all entries stay
positive, distinct and below $N$. There are $\asymp N^2$ parameters.

The three polynomials $x^2,y^2,z^2$ are linearly independent.
Set $v=0$ to eliminate the coefficient of $z^2$, then take $u=1$
and $v$ real or purely imaginary. Thus every nonzero integer
combination of the first three phases is an irrational multiple of a
nonzero integral homogeneous quartic. By Weyl's criterion the three
phases are jointly uniform. To see the one-variable reduction, choose
a primitive integer direction where that quartic is nonzero. Slice
the box into lines in this direction. The leading coefficient on
each line is the same irrational number. Weyl's estimate on long
lines is uniform in the lower coefficients, and the $O(N^{3/2})$
lines of length below $\epsilon\sqrt N$ contribute at most
$O(\epsilon N^2)$ points. Let $\epsilon\to0$.
This proves the desired positive proportion of parameters.

We finish by controlling repetitions of the same output. We give
the argument for any nonsquare integer $t$ so that we can use it
again. For the present example take $t=-1$ and $L=\sqrt N$.
Equal outputs in \eqref{eq:toy} determine $|u|^2$ and $\bar u v$.
Hence another pair has the form $(\lambda u,\lambda v)$ with
$|\lambda|=1$. By the lemma below we may discard fewer than half
the successful parameters, after which each output has boundedly
many preimages. This proves the proposition.
\end{proof}

\begin{lem}\label{lem:pack}
Use pairs of integers as elements of $\Z[\sqrt t]$, where
$t\ne0$ is a nonsquare integer. Write
$\overline{a+b\sqrt t}=a-b\sqrt t$ and $\Nm u=u\bar u$.
Take pairs $u,v$ with all four coefficients $O(L)$ and
$|\Nm u|\gg L^2$. After removing at most $\epsilon L^4$ pairs,
each remaining pair has only $O_{\epsilon,t}(1)$ images
$(\lambda u,\lambda v)$ with integral coefficients in the same box
and $\Nm\lambda=1$. The constants may also depend on the box bounds.
\end{lem}
\begin{proof}
Write $\lambda=(a+b\sqrt t)/q$ with $(a,b,q)=1$ and $q>0$.
Since $a^2-tb^2=q^2$, we have $(b,q)=1$.
For $q>1$, put $r=a/b\bmod q$. Integrality forces both $u,v$
to belong to
\[
\{X+Y\sqrt t:X+rY\equiv0\pmod q\},\qquad r^2\equiv t\pmod q.
\]
Every nonzero point of this lattice has nonzero norm divisible by
$q$, hence length $\gg_t\sqrt q$. By packing disjoint discs there
are $O_t(L^2/q)$ points in the box whenever a nonzero $u$ occurs.

The number of possible roots $r$ is $O_t(\tau(q))$. At an odd
prime not dividing $t$, each of at most two roots lifts uniquely
through the prime powers. At each prime dividing $2t$ the count is
$O_t(1)$. Indeed for an exponent exceeding $v_p(t)$, a root must
have valuation $v_p(t)/2$. Removing that power of $p$ leaves a unit
equation with at most two roots for odd $p$ and four at $2$, and
at most $p^{v_p(t)/2}$ free lifts. The bound at $2$ follows by
factoring the difference of two odd squares.
Thus the number of pairs allowing any $q>R$ is
\[
\ll_t L^4\sum_{q>R}\frac{\tau(q)}{q^2}=o_{R\to\infty}(L^4).
\]
For $q\le R$ the two coefficients of $\lambda=(\lambda u)\bar u/\Nm u$
are bounded, leaving only boundedly many possibilities.
\end{proof}

The rest of the paper makes two changes to this example. We replace
\eqref{eq:toy} by a parametrisation at any cancelling set of
coefficients. We also have to find a colour near zero when there is
no interval on which the colouring is constant.

\newpage
\section{A parametrisation at the cancelling vector}\label{sec:spin}
Fix a cancelling set $I$ as in Theorem~\ref{th:main}.
We want a family of solutions near the vector with entries $1$ on $I$
and $0$ off $I$. Its zero coordinates should vary independently,
as $x,y$ did in \eqref{eq:toy}.
Put $\mathbf e=\one_I\in\Q^4$ and let
$B_Q(\mathbf x,\mathbf y)=\sum_i c_i x_i y_i$.
For any $j\in I$ put $\mathbf f=(\mathbf e_j-\mathbf e/2)/c_j$
where $\mathbf e_j$ is the $j$th coordinate vector. Then
\[
Q(\mathbf e)=Q(\mathbf f)=0,\qquad B_Q(\mathbf e,\mathbf f)=1 .
\]
Both vectors are supported in $I$. Choose a rational orthogonal
basis $\mathbf g,\mathbf h$ of the perpendicular complement of
their span, taking first the coordinate vectors for all indices
outside $I$. The other basis vectors are supported in $I$. This is
possible by nondegeneracy and diagonalisation over $\Q$.
Write $b=Q(\mathbf g)$, $\Delta=-Q(\mathbf h)/b$. We have
\begin{equation}\label{eq:Witt}
Q(S\mathbf e+T\mathbf f+X\mathbf g+Y\mathbf h)
=2ST+b(X^2-\Delta Y^2).
\end{equation}
Taking determinants gives $\Delta\equiv\disc$ in $\Q^\times/(\Q^\times)^2$.

Let $K_0=\Q[\theta]$ with $\theta^2=\Delta$, meaning the quadratic
algebra $\Q[t]/(t^2-\Delta)$ also in the square case.
Write $\bar{\ }$ for the involution $\theta\mapsto-\theta$ and
$\Nm$ for the algebra norm. For nonsquare $\Delta$, write
$\Delta=s^2 t$ with $s\in\Q^\times$ and $t$ a squarefree integer,
and take $\theta=s\sqrt t$, $\OO_0=\Z[\sqrt t]$. For square $\Delta$
use the two evaluations at $\pm\sqrt\Delta$ to identify $K_0$
with $\Q\times\Q$. Take $\OO_0=\Z\times\Z$, with conjugation swapping
the two coordinates and norm their product.
For parameters $u,v\in\OO_0$ set
\begin{equation}\label{eq:P}
X+\theta Y=\bar u v,\qquad
\mathbf P(u,v)=\mathbf e\,\Nm u-\tfrac b2\mathbf f\,\Nm v
+\mathbf g X+\mathbf h Y .
\end{equation}
Taking norms gives $X^2-\Delta Y^2=(\Nm u)(\Nm v)$, which cancels
$2ST/b$ in \eqref{eq:Witt}. This is the same calculation as in
\eqref{eq:toy}, recovered for $(1,1,1,-1)$ by taking $I=\{3,4\}$,
$j=3$ and replacing $v$ by $2v$. The forms are rational in integral
coordinates. In particular we
will impose integrality by congruences, keeping the coefficient of
$\Nm u$ equal to one on $I$. The slots outside $I$ are exactly the
first $4-|I|$ entries of $(X,Y)$ in the chosen order. On $S=\Nm u\ne0$
the other slots are
\begin{equation}\label{eq:chart}
P_i=S+g_iX+h_iY-\frac{bf_i}{2S}(X^2-\Delta Y^2)\qquad(i\in I),
\end{equation}
where $f_i,g_i,h_i$ here denote vector coordinates.

\begin{lem}\label{lem:geom}
The four quadratic polynomials $P_i$ are linearly independent.
Their squares have exactly one relation up to multiples,
\begin{equation}\label{eq:only}
\sum_i c_i P_i^2=0 .
\end{equation}
Each $P_i$ is nonsingular as a quadratic form in four variables.
\end{lem}
\begin{proof}
Equation \eqref{eq:only} follows from \eqref{eq:Witt}.
Over the reals the image contains the whole chart $S>0$ on the
quadric, since one can take $u=\sqrt S$ and $v=(X+\theta Y)/\bar u$.
A polynomial vanishing there is divisible by $Q$. Indeed substitute
$T=-b(X^2-\Delta Y^2)/(2S)$ and clear denominators. The resulting
polynomial vanishes on an open set, so divisibility holds after
inverting $S$, hence before inverting it since $Q$ is irreducible
and coprime to $S$. This proves both independence assertions.

Over a splitting field use $u=(u_+,u_-)$, $v=(v_+,v_-)$
in the two embeddings. Then $P_i$ is bilinear between
$(u_+,v_+)$ and $(u_-,v_-)$. The determinant of its matrix is
\[
-\frac b2 e_i f_i-\frac14\left(g_i^2-h_i^2/\Delta\right)
=-\frac b{4c_i}\ne0.
\]
The equality follows by evaluating the dual quadratic form at the
$i$th coordinate functional, first in the original basis, then in
\eqref{eq:Witt}. This proves nonsingularity.
\end{proof}

\subsection{Parameter samples}
Fix a positive integer $d$. In the field case use integral coordinates
on $\OO_0^2$ at scale $L=\sqrt{N/d}$ in all four directions.
In the split case use $\OO_0=\Z\times\Z$ and scale the two vectors
$(u_+,v_+)$ and $(u_-,v_-)$ by $L_1,L_2$ respectively, where
\[
L_1=2^j,\quad N^{1/5}\le L_1\le N^{1/3},\qquad L_2=N/(dL_1).
\]
Use all these scales with multiplicity. This is where the logarithm
in $\wgt(N)$ comes from. Each of the $\asymp\log N$ choices gives
the same order of magnitude, and we keep the two scales far apart
to simplify the equidistribution argument. In both cases
$d P_i(u,v)/N=P_i(U)$ for the rescaled point $U$.
Choose a fixed bounded Jordan measurable region of positive volume
in the rescaled real coordinates where $0<P_i<1$ for all $i$,
$\Nm u>0$ and the absolute values of the archimedean components
of $u$ are bounded away from zero. Also prescribe a nonempty union
of fixed residue classes of the integral parameters making $dP_i$
integral for all $i$. We call the resulting multiset a sample.
For each choice of scales there are
$(c_0+o(1))(N/d)^2$ parameters for some $c_0>0$, uniformly since
every side tends to infinity. Thus each sample has size
$\asymp\wgt(N)$ with constants allowed to depend on that sample.

\subsection{Multiplicity across all scales}
For each $\varepsilon>0$ we can delete at most an $\varepsilon$
fraction of a fixed sample, for all sufficiently large $N$, leaving
multiplicity bounded in terms of the sample and $\varepsilon$.
Indeed equal outputs determine $\Nm u$ and $\bar u v$, so any other
pair is $(\alpha u,\alpha v)$ with $\Nm\alpha=1$.

In the field case apply Lemma~\ref{lem:pack} with $L=\sqrt{N/d}$,
since $|\Nm u|\gg L^2$. Its allowed exceptional fraction in the
full box can be chosen arbitrarily small compared with the fixed
positive proportion occupied by the sample.

In the split case remove parameters for which either vector of length
scale $L_i$ has ordinary gcd greater than $R$. For each vector the
cost is $O(\sum_{R<g\ll L_i}(L_i/g)^2)=O(L_i^2/R)$ by the restriction
on its first entry. This suffices also after summing over the scales.
Now $\alpha=(a/b,b/a)$ in lowest terms has $|b|$ dividing the first gcd
and $|a|$ dividing the second. There are $O(R^2)$ choices.
Each fixed integral pair belongs to only boundedly many scales by
the upper and lower bounds on $|u_+|/L_1$. This proves the assertion.

\section{What replaces the circle for an arbitrary colouring?}\label{sec:bridge}

\subsection{Three kinds of information}
For a long interval $[N]$ we record the size $n/N$, the residues
of $n$, and certain square phases. We describe the probability
spaces explicitly. Averages on finite sets always use normalised
counting measure.

\paragraph{Residues.}
A uniform element of $\Z_p$ is a string of independent uniform
base-$p$ digits, beginning with the units digit. Its first $a$
digits are its residue modulo $p^a$. Use independent strings at
different primes to obtain a uniform element of
$\whZ=\prod_p\Z_p$. The Chinese remainder theorem gives a uniform
residue modulo every fixed integer. Addition and multiplication
are performed at every finite precision. A unit has nonzero first
digit. A prescribed class modulo $p^a$ has probability $p^{-a}$.
When using a rational polynomial we clear its denominators before
testing any prescribed congruence.

\paragraph{Square phases.}
If we know $\beta n^2\bmod1$, we cannot in general read off
$\beta n^2/2\bmod1$. For each frequency we therefore keep an
entire string of circle coordinates. For a finite or countable
index set $\mathcal L$, possibly empty, put
\[
H=\{(h_{\ell,k})_{\ell\in\mathcal L,\ k\ge1}:
h_{\ell,k}\in\T,\quad h_{\ell,k}=(k+1)h_{\ell,k+1}\}.
\]
The intended coordinate is $\beta_{\ell,N}n^2/k!\bmod1$.
Choose the first angle uniformly and at each step choose one of its
$k+1$ preimages uniformly, independently across strings. At every
fixed level any finite list of distinct strings gives independent
uniform angles. This specifies a translation-invariant probability
law, called Haar measure. Addition is coordinatewise. For any
positive integer $b$ there is a unique continuous division by $b$,
given for $l$ large enough by
\[
(h/b)_{\ell,k}=\frac{l!}{b k!}\,h_{\ell,l}
\qquad (b k!\mid l!).
\]
The compatibility relations give independence of $l$ and both
inverse identities. Rational multiples therefore have their usual
meaning. The topology on both $H$ and $\whZ$ is that of convergence
on every fixed finite list of coordinates.

Use the product probability space
\[
Y=[0,1]\times\whZ\times H,\qquad d\mu_Y=dt\,da\,dh.
\]
On these compact spaces continuous functions of finitely many
coordinates approximate continuous functions uniformly, and bounded
measurable functions in $L^1$ or $L^2$. One can see the latter first
for sets by approximation by finite unions of cylinder sets, then
for simple functions. We will use these facts also for products of
the spaces.

\subsection{The model for a sample}
Given a sample from Section~\ref{sec:spin}, make three independent
choices.
\begin{enumerate}[label=(\roman*)]
\item Choose $U$ uniformly by volume in its rescaled real region.
\item Choose $V$ uniformly in $\whZ^4$ subject to the prescribed
congruences on the integral parameters.
\item Choose three of $h_1,h_2,h_3,h_4$ independently uniformly
in $H$ and determine the fourth by
\[
\textstyle\sum_i c_i h_i=0 .
\]
\end{enumerate}
The last rule gives the uniform law on the subgroup $H_Q$ defined
by this relation. It is independent of the choice of the three
free entries, since solving for the remaining entry is a group
isomorphism from $H^3$ onto $H_Q$. Put
\begin{equation}\label{eq:points}
Y_i=(P_i(U),dP_i(V),h_i)\in Y .
\end{equation}
The factor $d$ has already been absorbed in the real scaling.
A marginal is the distribution of a single $Y_i$.

\begin{prop}[Transfer to square phases]\label{pr:bridge}
Suppose $N\to\infty$ along any sequence. Let $f_{1,N},\ldots,f_{r,N}$
indicate a colouring of $[N]$, and $f_{r+1,N},\ldots,f_{r+s,N}$
indicate further subsets. There is a subsequence, one space $H$
as above, and measurable functions $B_\lambda:Y\to[0,1]$ with
\begin{equation}\label{eq:cover}
\int_Y B_\lambda\,d\mu_Y=\lim_{N\to\infty}\E_{n\le N} f_{\lambda,N}(n),
\qquad \sum_{c=1}^r B_c=1\quad\text{almost everywhere}.
\end{equation}
For any fixed sample whose four marginals have $L^2(\mu_Y)$ densities
and any four labels $\lambda_i$, we have the implication
\[
\E\prod_i B_{\lambda_i}(Y_i)>0
\quad\Longrightarrow\quad
\liminf_{N\to\infty}\frac1{\wgt(N)}
\sum_{\substack{\mathbf x\in[N]^4,\ Q(\mathbf x)=0\\x_i\ {\rm distinct}}}
\prod_i f_{\lambda_i,N}(x_i)>0
\]
along the subsequence.
\end{prop}

The order of choice matters. We may inspect the functions $B_\lambda$
before choosing the sample. Its marginal densities need only have
finite $L^2$ norm for that particular choice. We prove the proposition
in Sections~\ref{sec:binary}--\ref{sec:nil}. First we explain why it
suffices, using the circle argument from Section~\ref{sec:circle}.

\section{Finding one colour for all targets}\label{sec:end}

Suppose Theorem~\ref{th:main} fails. There is a sequence of colourings
and dense sets with $N\to\infty$ on which the maximum over colours of
the minimum over the required targets of the distinct-entry count
divided by $\wgt(N)$ tends to zero. Apply Proposition~\ref{pr:bridge}
to the corresponding indicators. By \eqref{eq:cover} each additional
target has integral at least $\delta$.

\subsection{The asymmetric choice}
Let $V_k$ be a decreasing basis of open neighbourhoods of $0$ in $H$.
Define a neighbourhood of zero in the model by
\[
q_k=\prod_{p\le k}p^k,\qquad
E_k=[0,2^{-k})\times q_k\whZ\times V_k .
\]
By \eqref{eq:cover}, one colour $c$ satisfies
\begin{equation}\label{eq:small}
\E_{E_k} B_c\ge 1/r
\end{equation}
on an infinite set of indices $\mathcal K$, where the expectation is
with respect to normalised restriction of $\mu_Y$. In particular
$\int B_c>0$, since even a single $E_k$ has positive measure.
This is the point at which the choice also becomes available as a
dense target in the limiting argument.

Write $B=B_c$. Fix any one of $A=B_c,B_{r+1},\ldots,B_{r+s}$.
We will prove positivity for $B$ outside $I$ and $A$ on $I$, with $c$ and $\mathcal K$
unchanged. Each target may use its own fixed parameter sample.

The aim is to make the base coordinates $(t_i,a_i)$ of the points
in \eqref{eq:points} close to one fixed cell for $i\in I$ and close
to zero for $i\notin I$. Call these the target and small indices
respectively. Write $m=|I|$ and $\delta_0=\int_Y A>0$.

\subsection{Choosing a cell and a common multiplier}
At level $k$ partition the base $[0,1]\times\whZ$ into cells
$D$ given by a dyadic interval of length $2^{-k}$ and a residue
class modulo $q_k$. Endpoints of intervals have measure zero.
For any $\eta>0$ there is a fixed cell $D_0$ at some level $k_0$
in the strip $\delta_0/8<t<1-\delta_0/8$ and a function
$b_0:H\to[0,1]$ such that
\begin{equation}\label{eq:fibre}
\int_H b_0\ge\delta_0/4,\qquad
\E_{(t,a)\in D_0}\|A(t,a,\cdot)-b_0\|_1\le\eta .
\end{equation}
Indeed replace $A$ by its average on each base cell, keeping $h$
fixed. The $L^1$ error tends to zero by finite-coordinate approximation.
The cells wholly inside the strip with average at least $\delta_0/4$
have total measure bounded below in terms of $\delta_0$, since the
discarded ends have total length at most $\delta_0/4+o(1)$.
One such cell has the required small error. Take $b_0$ to be its
average as a function of $h$. In particular
$\tau=\int_H b_0^m\ge(\delta_0/4)^m$.

Use the notation $K_0,\OO_0,\theta,\Delta$ of Section~\ref{sec:spin}.
Choose a fixed finite set $\mathcal S$ of exceptional primes containing
$2$, all primes at which $\Delta$ is not a unit,
and all primes needed to make the following conditions hold outside
$\mathcal S$.
\begin{itemize}
\item $1,\theta$ form an integral local basis and all coefficients
in \eqref{eq:P} and \eqref{eq:chart} are integral.
\item The four quadratic forms $P_i$ remain nonsingular modulo $p$.
\end{itemize}
This is possible by Lemma~\ref{lem:geom}. This set is unrelated to
the bad primes for the binary forms in Section~\ref{sec:binary}.

For $(t,a)\in D_0$ put $e_p=\vp(a_p)$ and
$d=\prod_{p\le k}p^{e_p}$, ignoring the null set where any $a_p=0$.
Multiplying a parametrised solution by $d$ will give its target
entries the correct valuations at the first primes. At the finitely
many exceptional primes we also arrange that the remaining units
are squares. Put $j_2=3$ and $j_p=1$ for odd primes. We claim that
for all sufficiently large $k$ a proportion $\gg_Q1$ of the level
$k$ subcells of $D_0$ satisfy
\begin{equation}\label{eq:scalar}
e_p\le k/2\quad(p\le k),\qquad
a_p/d\equiv1\pmod{p^{j_p}}\quad(p\in\mathcal S).
\end{equation}
For large $k$ the first condition makes the second readable from the subcell.
The basis and $\mathcal S$ are fixed in terms of $Q,I$.

To see the claim, condition on all coordinates at primes up to
a fixed $k_1\ge\max(k_0,\max\mathcal S)$. The second condition
asks that the product of $p^{e_p}$ over $k_1<p\le k$ lie in one
specified unit class modulo $M_0=\prod_{p\in\mathcal S}p^{j_p}$.
This product becomes uniform on the unit classes as $k\to\infty$.
Indeed $e_p$ has probability $(1-1/p)p^{-a}$ of taking value $a\ge0$
at each new prime, independently. For any nonprincipal character
$\chi$ modulo $M_0$ the mean of $\chi$ on the product has modulus
\[
\prod_{k_1<p\le k}\left|\frac{1-1/p}{1-\chi(p)/p}\right|
=\exp\left(-\sum_{k_1<p\le k}\frac{1-\Re\chi(p)}p+O(1)\right)
\longrightarrow0
\]
by Mertens' theorem in fixed progressions. Character orthogonality
gives the assertion, uniformly in the required unit class.
The first condition fails with probability $o(1)$, by a union bound
$k2^{-\lfloor k/2\rfloor}$ at new primes and finiteness of the old
valuations almost surely. This proves the claim.

For each sufficiently large $k\in\mathcal K$, choose a subcell $D$
satisfying \eqref{eq:scalar} and
\begin{equation}\label{eq:subcell}
\E_{(t',a')\in D}\|A(t',a',\cdot)-b_0\|_1\ll_Q\eta .
\end{equation}
Such a choice follows by averaging \eqref{eq:fibre} over the good
subcells. Fix a representative $(t,a)$ of $D$, put
$m_p=k-e_p$ for $p\le k$ and $\ell=2^{-k}$. We now construct a
sample with this multiplier $d$. All estimates below involving
$\delta_0$ are uniform in the chosen cells and in $\eta$.

\subsection{Real parameters and the primes up to \texorpdfstring{$k$}{k}}
Let $J$ be the interval of $D$. In the rescaled real coordinates
write $u=u_0+\theta u_1$ and $S=\Nm u$. Take $S$ in the middle half
of $J$, take $u_1$ in a sufficiently small fixed interval about zero,
and set $u_0=\sqrt{S+\Delta u_1^2}>0$. Use independent ranges for
$X,Y$, namely $(0,\ell)$ for coordinates corresponding to small
indices, and $(-\epsilon_1\ell,\epsilon_1\ell)$ for the remaining
coordinates. Put $v=(X+\theta Y)/\bar u$. Here $\epsilon_1>0$ is
fixed sufficiently small in terms of the basis. This is a bounded
Jordan region of positive volume. The absolute volume element in these
coordinates is a fixed constant times
\[
\frac{dS\,du_1\,dX\,dY}{2u_0 S}.
\]
Thus $X,Y$ are independent uniform on their ranges and independent
of $S$. The components of $u$ in all embeddings are bounded away from
zero. At target indices the linear part $g_i X+h_iY$ of the
perturbation in \eqref{eq:chart} uses only the shorter ranges,
since each small direction is a coordinate vector. For large $k$ the
quadratic term is $O_{Q,\delta_0}(\ell^2)$. Hence all target values lie
in $J$, and each has density $O_{Q,\delta_0}(1/\ell)$ there by the derivative
$1+O_{Q,\delta_0}(\ell^2)$ in $S$. In particular $0<P_i<1$ for all $i$.

At each $p\le k$ write $\OO_{0,p}$ for pairs of $p$-adic integers
with the same multiplication as in $\OO_0$. Choose $u$
with additive Haar law subject to
\begin{equation}\label{eq:unit}
\Nm u\in a_p/d+p^{m_p}\Z_p .
\end{equation}
This has positive probability. At the good primes the unit norm
map is onto as can be seen directly.
Modulo an odd good prime the sets of possible $x^2$ and
$a_p/d+\Delta y^2$ both have size $(p+1)/2$ and hence intersect.
At least one derivative of $x^2-\Delta y^2$ is then nonzero. Vary
that coordinate one digit at a time to obtain every required lift. At $p\in\mathcal S$,
\eqref{eq:scalar} makes the entire coset consist of squares of units
for sufficiently large $k$, and a scalar has norm its square.
At odd primes lift the root $1$ one digit at a time using the unit
derivative $2$. At $2$, start modulo $8$. For $a\ge3$ adding
$2^{a-1}$ to an odd root changes its square by $2^a$ modulo
$2^{a+1}$, so the lift can always be continued.
Normalised additive Haar on the units equals multiplicative Haar,
since multiplication by any unit preserves volume. The norm
pushes it to Haar on its image. Restricted as in \eqref{eq:unit},
$S$ is therefore uniform on that additive coset, since the coset
is a translate by multiplication of an open subgroup of units.

Take $X,Y$ independently uniform in $p^{m_p}\Z_p$, except that
at $p\in\mathcal S$ the directions supported inside $I$ are taken
in $p^{m_p+C_p}\Z_p$ for a fixed sufficiently large $C_p$ to clear
the denominators of their linear coefficients. In particular
the small coordinates always have the full range $p^{m_p}\Z_p$.
For all large $k$, $X+\theta Y$ belongs to $\OO_{0,p}$ even at the
exceptional primes. For each $u$ the map $v\mapsto\bar u v$ preserves
additive Haar. Thus these choices with $v=(X+\theta Y)/\bar u$ amount
to normalised Haar restriction on a compact open set of positive measure,
a union of finitely many residue classes. They ensure $X,Y$ are
independent of $S$.

For fixed $X,Y$ the map in \eqref{eq:chart} has the form
$S\mapsto S+A_i+B_i/S$, where $A_i,B_i\in p^{m_p}\Z_p$.
For $B_i$ this uses $2m_p-O_Q(1)\ge m_p$ at the finitely many
exceptional primes. This map is an isometry of the unit coset
in \eqref{eq:unit} onto itself, since the difference at $S,S'$
is $(S-S')(1-B_i/(SS'))$. It permutes the subcosets at every
higher precision. After multiplying by $d$, each target coordinate
is uniform on $a_p+p^k\Z_p$, while the small coordinates are jointly
uniform on their copies of $p^k\Z_p$. These conditions ensure
integrality of $d\mathbf P$ at all primes, since all primes above $k$
are good. Taken together they define the required fixed finite
congruence conditions for this sample.

\subsection{The tail primes}
For $p>k$ take the original unrestricted Haar law on $\OO_{0,p}^2$.
Each $P_i$ is a nonsingular quadratic form in four variables modulo $p$.
Its value has a density $\rho_p$ on $\Z_p$ satisfying
\begin{equation}\label{eq:tail}
\sup|\rho_p-1|\ll 1/p,\qquad \int\rho_p^2\le1+O(p^{-2}).
\end{equation}
The count modulo $p$ for each value is $p^3+O(p^2)$ by
orthogonality. Indeed each nonzero Fourier frequency gives a sum
of modulus $p^2$ by diagonalising and using four Gauss sums of
modulus $\sqrt p$. The latter bound follows by squaring and
changing variables from $x,y$ to $x-y,x+y$. Removing the zero vector
and lifting gives a primitive contribution $1+O(1/p)$. The part
divisible by $p$ in all coordinates contributes
$p^{-2}\one_{p^2\mid x}\rho_p(x/p^2)$ at $x$. Iteration constructs
the density with the asserted bound and its mean is one. Multiplication
by $d$ is a unit operation here. The product densities have bounded
$L^2$ norm uniformly in $k$ by independence and $\prod_{p>k}(1+O(p^{-2}))\ll1$. To see convergence without any pointwise limit
theorem, for the partial products $R_l,R_j$ up to primes $l>j>k$
we have
$\|R_l-R_j\|_2^2=\|R_l\|_2^2-\|R_j\|_2^2$ by the mean-one property.
They are Cauchy in $L^2$, and the limit gives the right integrals
on every finite list of residue conditions. Thus the base $(t_i,a_i)$ of each
target point has bounded $L^2$ density relative to the normalised
cell $D$, with a constant depending at most on $Q,\delta_0$ and
the fixed basis.

We will need more than individual marginals when two indices are
small. At all $p>k$ temporarily condition $u$ to be primitive,
meaning $u\notin p\OO_{0,p}$. The probability cost is at most
$\sum_{p>k}p^{-2}\ll1/k$, and the conditional law is still a
product over primes. For each primitive $u=u_0+\theta u_1$ the two
coefficients of $\bar u v$ are individually Haar as $v$ varies,
since the linear forms in its coordinates have rows
$(u_0,-\Delta u_1)$ and $(-u_1,u_0)$, each with a unit entry.
They are jointly independent Haar when $\Nm u$ is a unit. Conditional
on primitivity the probability of nonunit norm is zero at inert
primes and $2(p-1)/(p^2-1)=2/(p+1)$ at split primes.

Consequently the local operator taking a function of the second
coordinate to its conditional expectation given the first fixes
constants. On mean-zero $L^2$ its norm is at most $2/(p+1)$,
since the independent component is zero there and the remaining
conditional expectation is a contraction with Haar marginals.
The product operator on mean-zero functions has norm at most
$\sup_{p>k}2/(p+1)$. For a finite product decompose each factor
orthogonally into constants and mean-zero functions. Every nonconstant
tensor summand contains at least one such contraction. Pass to the
infinite product by density of cylinder functions. This avoids a
joint absolute continuity assumption for the full pair.

\subsection{The quadratic frequencies and the lower bound}
Since $m\ge2$, choose distinct $i_0,i_1\in I$.
Choose all $h_i$ except $h_{i_0}$ independently Haar and solve the
relation in $H_Q$. Write $h_{i_1}=h$, $h_i=h+v_i$ for
$i\in I\setminus\{i_0,i_1\}$. Then $h$, the $v_i$ and the small
$h_i$ are independent Haar and
\[
h_{i_0}=h-\sum_{i\in I\setminus\{i_0,i_1\}}\frac{c_i}{c_{i_0}}v_i
-\sum_{i\notin I}\frac{c_i}{c_{i_0}}h_i .
\]
This uses exactly the cancellation on $I$ and the continuous rational
automorphisms of $H$. Restrict the small $h_i$ to $V_k$ and the
$v_i$ to one sufficiently small fixed open neighbourhood $V$ of zero,
with normalised Haar laws. By translation continuity in $L^1(H)$
and telescoping the product, we can choose $V$ so that for all large $k$
and all the allowed shifts
\begin{equation}\label{eq:translate}
\int_H \prod_{i\in I} b_0(h_i)\,dh\ \ge\ \tfrac12\tau .
\end{equation}
Indeed the product integral tends to $\int b_0^m$ as all shifts
tend to zero. The law of each target $h_i$ is still Haar and
independent of the base variables.

Write $\E_k$ for the model expectation after these restrictions
on $H$, with the unconditioned tail law at $p>k$. Under the temporary
primitivity conditioning the small marginals are precisely uniform
on $E_k$. The real, prescribed finite and $H$ coordinates of the
small indices are independent of one another and of the tail.
Thus for two small indices we can apply the product operator estimate
above to the functions obtained by integrating these other coordinates
out of $B$. Removing the conditioning, we obtain in all cases
\begin{equation}\label{eq:smallprod}
\E_k\prod_{i\notin I} B(Y_i)
=(\E_{E_k}B)^{4-m}+O(1/k)\ge r^{-(4-m)}-O(1/k).
\end{equation}
For one small index only its marginal was needed. For none the
product is one.

Now replace each $A(Y_i)$ at a target index by $b_0(h_i)$.
The cost in the product expectation for each factor is at most
\[
O_{Q,\delta_0}\left(\E_{(t',a')\in D}
\|A(t',a',\cdot)-b_0\|_{L^1(H)}\right)^{1/2}
\ll_{Q,\delta_0}\sqrt\eta
\]
by the marginal $L^2$ bound, Cauchy--Schwarz and \eqref{eq:subcell}.
After replacement, condition on everything except $h$ and use
\eqref{eq:translate} and \eqref{eq:smallprod}. We get
\begin{equation}\label{eq:positive}
\E_k\prod_{i\notin I}B(Y_i)\prod_{i\in I}A(Y_i)
\ \ge\ \tfrac12(\delta_0/4)^m r^{-(4-m)}
-O_{Q,\delta_0}(\sqrt\eta)-O(1/k).
\end{equation}
This is why no independence of the target base points was needed.
Choose $\eta$ sufficiently small first, and then fix $k$ sufficiently
large in $\mathcal K$, so the right side is positive.

The restrictions on the angles cost only the positive factor
$m_H(V_k)^{4-m}m_H(V)^{m-2}$ when we return to the full law, by
nonnegativity. Here $m_H$ is uniform probability on $H$.
Each unrestricted marginal has a finite $L^2(\mu_Y)$ density
by the computations at the real place, the finitely many constrained
primes and \eqref{eq:tail}. For small indices this last estimate
applies just as it does for the targets. The cell sizes are fixed.
Proposition~\ref{pr:bridge} now gives a positive lower limit for
the normalised count. This works for every target with the same
colour $c$. There are finitely many targets, so their minimum still
has positive lower limit, a contradiction. This proves
Theorems~\ref{th:main} and \ref{th:class} subject only to
Proposition~\ref{pr:bridge}. \hfill$\square$

\section{Uniformity and binary forms}\label{sec:binary}

We turn to Proposition~\ref{pr:bridge}. We need to approximate
each input without disturbing the weighted count. For this we
shall prove that a small $U^3$ norm in any one place suffices.

For functions on $[N]$ extended by zero put
\begin{equation}\label{eq:operator}
T_N(f_1,f_2,f_3,f_4)=
\frac1{\wgt(N)}\sum_{\substack{\mathbf x\in[N]^4\\Q(\mathbf x)=0}}
\prod_{i=1}^4 f_i(x_i).
\end{equation}
Here repeated entries are included. For $U^3[N]$ take the norm of the zero extension on a cyclic group of
order $>10N$ divided by the norm of $\one_{[N]}$ there.

\begin{prop}\label{pr:cont}
For mixed signs we have $T_N(\one,\one,\one,\one)\ll_Q1$.
Along any sequence $N\to\infty$, for $1$-bounded inputs,
\[
\min_i\|f_i\|_{U^3[N]}=o(1)\quad\Longrightarrow\quad T_N(f_1,f_2,f_3,f_4)=o(1).
\]
Solutions having a repeated entry contribute $o(1)$ in absolute value.
\end{prop}
In the definition of the interval norm the ratio is independent
of the modulus, by lifting cubes with vertices in $[N]$ to the
integers. Equivalently the eighth power is the average of
$\prod_{\omega\in\{0,1\}^3}\mathcal C^{|\omega|} f(n+\omega\cdot h)$
over such integer cubes, with $\mathcal C$ denoting conjugation.
On a finite cyclic group we use the same formula averaged over
all $n,h_1,h_2,h_3$ in that group.

\paragraph{Why use two variables at a time?}
For $x^2+y^2+z^2=w^2$ one can write
$(w-z)(w+z)=x^2+y^2$. If $ab$ is fixed and a prime divides
$ab$ exactly once, we may move it from $a$ to $b$ or back again.
Moving several factors of comparable total size gives many
transformations of $(w,z)$ on the same scale. After squaring an
average over these transformations one encounters four linear
forms in two variables. Three Cauchy--Schwarz steps then suggest
$U^3$ control. There is a complication. The number of possible
$(x,y)$ is a highly uneven weight. Section~\ref{sec:weight}
explains how to handle it, and Section~\ref{sec:rot} implements the
averaging. For other coefficients the two factors may first have
to be separated modulo primes.

\subsection{Grouping the variables}
It suffices to work along each subsequence on which a fixed slot
attains the minimum in Proposition~\ref{pr:cont}. After reordering
and possibly changing the overall sign, write the equation as
\begin{equation}\label{eq:pair}
ax^2+by^2=cz^2+dw^2,\qquad a,c,d>0,\quad b\ne0,
\end{equation}
with the chosen slot in $x,y$. In signature $(2,2)$ group like signs.
Otherwise put the singleton sign on the left with a variable of the
opposite sign, choosing the latter as needed. Define
\[
E=\Q[T]/(T^2+ab),\quad E'=\Q(\sqrt{-cd}),\qquad
u=ax+Ty,\qquad m=F(u)=\Nm_{E/\Q}u=a(cz^2+dw^2).
\]
Write $t=-ab$. For nonsquare $t$ use the lattice
$\OO=\Z[T]$ in $E$, with coordinates $X+TY$ and
$F(X+TY)=X^2-tY^2$. For square $t$ use the two evaluations at
$\pm\sqrt t$ to identify $E$ with $\Q\times\Q$. Here
$\OO=\Z\times\Z$ and $F$ is the product. Thus $u\in\OO$ in
both cases. Conjugation sends $T$ to $-T$.
Away from the prime divisors of $2abcd$ put
\[
\chi_1(p)=\left(\frac{-ab}{p}\right),\qquad
\chi_2(p)=\left(\frac{-cd}{p}\right).
\]
These are quadratic characters by quadratic reciprocity, taking
the principal character for square radicands. In particular $\chi_2$
is nonprincipal. The character $\chi_1\chi_2$ is principal precisely
when $abcd=\disc$ is a square. We call a prime split or inert for
one of the forms according as the corresponding sign is $+1$ or $-1$.
The shorthand refers to factorisation into two distinct linear forms
modulo $p$ in the first case and no such factorisation in the second.

\subsection{The complementary pair}
Fix a finite set $S$ containing all prime divisors of $2abcd$.
Put
\[
\rho(m)=\prod_{\substack{p\notin S\\\chi_2(p)=1}}(1+\vp(m))
\prod_{\substack{p\notin S\\\chi_2(p)=-1}}\one_{2\mid\vp(m)}
\prod_{p\in S}(1+\vp(m))\qquad (m>0).
\]
The number of complementary pairs is $\ll_Q\rho(m)$.
To prove this, write
\[
U^2+cdV^2=n,\qquad (U,V)=(cz,w),\qquad n=(c/a)m .
\]
We may assume $n$ integral. Divide $U,V$ by their gcd $g$ and
put $n'=n/g^2$. In the resulting primitive pair $(U',V')$, the
second entry is invertible modulo $n'$. The ratio $U'/V'$ is a
root of $r^2\equiv-cd\bmod n'$. Each root gives $O_Q(1)$ pairs.
Indeed the lattice $U'\equiv rV'\bmod n'$ has all nonzero vectors
of length $\gg_Q\sqrt{n'}$ by norm divisibility, and the ellipse
is in a box of that scale.

For $p\notin S$ with $p^e\parallel n$ sum over $0\le j=v_p(g)\le e/2$.
The number of roots modulo $p^{e-2j}$ is one at exponent zero,
and otherwise two at a split prime and zero at an inert prime.
The sum is therefore $e+1$ or $\one_{2\mid e}$, respectively.
At $p\in S$ the root bound from Lemma~\ref{lem:pack} gives a total
$O_Q(e+1)$. Multiplying by the Chinese remainder theorem proves the
claim, since replacing $n$ by $m$ shifts the exponents at $S$ by
bounded amounts.

We can also dispose of repeated entries. If $x_i=x_j$ and $c_i+c_j\ne0$,
the resulting ternary form either has no positive zeros or expresses
a definite binary form as a constant times a square. Fix the singleton
variable and apply the same binary bound to obtain $O_Q(N^{1+o(1)})$
solutions. If $c_i+c_j=0$, positive solutions require the negative
ratio of the two remaining coefficients to be a rational square.
This forces $\sigma=1$, and the $O(N^2)$ repetitions are then negligible.

\subsection{Local weights}
For $u$ uniform in the two $p$-adic coordinates of $\OO$, let
$g(p^h)=\Pr(p^h\mid F(u))$, $g_p=g(p)$. We have
\begin{equation}\label{eq:g}
g_p=(1+\chi_1(p))/p-\chi_1(p)/p^2\quad(p\notin S),
\qquad g(p^h)\ll (h+1)p^{-h}\quad(h\ge1).
\end{equation}
At a split prime outside $S$ the norm is a product of two
independent uniform coordinates. Indeed in the field case the two
roots of $t$ lift to all precisions and the linear change of
coordinates is invertible. The valuation then has mass
$(h+1)(1-1/p)^2p^{-h}$ at $h\ge0$. At an inert prime it is twice
the common divisibility exponent. This proves the formula for $g_p$.
To prove the bound at every prime in the field case, separate out
$j=\min(v_p(X),v_p(Y))$. The range $2j\ge h$ costs at most $p^{-h}$.
Otherwise after division by $p^j$ the second coordinate must be a unit
and the ratio must be a root of $t$ modulo $p^{h-2j}$. There are
$O_Q(1)$ such roots by Lemma~\ref{lem:pack}, so each $j$ costs
$O_Q(p^{-2j}p^{-(h-2j)})$. In the product lattice the split formula
holds at every prime.

Take $W$ fixed and larger than every prime in $S$. Write
$\ang{\cdot}$ for expectation with respect to independent Haar
coordinates at the primes under consideration. Put
\begin{equation}\label{eq:H}
H_\infty(m)=
\prod_{\substack{p\le W\\p\in S\ {\rm or}\ \chi_2(p)=1}}(1+\vp(m))
\prod_{\substack{p\le W\\p\notin S,\ \chi_2(p)=-1}}(1-\one_{p\parallel m}).
\end{equation}
Denote by $H_Y$ the result of restricting the divisor expansion of
the first product to $d\le Y$, leaving the last product unchanged.
This is a nonnegative periodic function on $\Z$, including at $0$.
We have
\begin{equation}\label{eq:Hmean}
\ang{H_\infty(F(u))}\ll(\log W)^\sigma,\qquad
\ang{H_\infty(F(u))-H_Y(F(u))}\ll_W Y^{-1/2}.
\end{equation}
Indeed for $p\notin S$ the local mean is
$1+(1+\chi_1(p))\chi_2(p)/p+O(p^{-2})$. The first estimate follows
from Mertens' theorem for progressions and the character criterion
above. The second follows by inserting $(d/Y)^{1/2}$ in the tail
and using \eqref{eq:g} at finitely many primes.

\section{A positive majorant and its removal}\label{sec:weight}
We need a short divisor sum with two properties. It should dominate
the representation bound, and its average against products of four
linear-form weights should change little when it is replaced by its
mean. For split primes the main issue is the number of large divisors.
For inert primes we need a sieve with almost the full saving from
excluding $p\parallel m$. We handle the two tasks separately, then use
the Chinese remainder theorem. The small numerical constants below
merely ensure that the periods in the final count are short enough.

Set $X=C_Q N^2$ with $C_Q$ large enough that all relevant
positive norms are at most $X$. Put $\epsilon=10^{-5}$, $Z=X^\epsilon$
and $A=10/\epsilon$. Take $\mathcal M$ to be the primes in $(W,Z]$.
For $m\ge1$ let $\rho_{\mathcal M}(m)$ be the part of $\rho(m)$ on
these primes. In this section split and inert refer to $E'$, the
field of the complementary pair. The random input to these weights
is the norm from $E$ in \eqref{eq:g}.
\subsection{A positive divisor sum}
Write $t_j=2^j/\epsilon$, $z_j=X^{1/t_j}$ and $a_j=A/\log z_j$.
Use indices $0\le j\le J$ with $\log z_j\ge100A$. We may suppose $X$
sufficiently large that $J$ exists. Set
\[
U_j(m)=\sum_{\substack{d\mid m,\ d\le X^{2\epsilon}\\
p\mid d\ \Rightarrow\ p\in\mathcal M,\ \chi_2(p)=1,\ p\le z_j}}
d^{a_j},\qquad
U=U_0+\sum_{j=0}^J e^{-t_j} U_j .
\]
The sum includes prime powers. We claim the pointwise inequality
\begin{equation}\label{eq:tilt}
\prod_{\substack{p\in\mathcal M\\\chi_2(p)=1}}(1+\vp(m))\le U(m)
\qquad(1\le m\le X).
\end{equation}
Let $b_j$ be the part of $m$ supported on the split primes used in
$U_j$. If $b_0\le X^\epsilon$, all its divisors occur in $U_0$.
Otherwise choose the last $j$ with $b_j>X^\epsilon$.
Take the shortest prefix $b$ of the increasing list of prime factors
of $b_j$, with repetitions, whose product exceeds $X^\epsilon$.
Then $b\le X^{2\epsilon}$. Pairing complementary divisors gives
\[
U_j(m)\ge \sum_{d\mid b} d^{a_j}\ge
\tau(b)b^{a_j/2}\ge\tau(b)\exp(5t_j).
\]
If $j<J$, then $b_{j+1}\mid b$ and at most $2t_j$ prime factors of
$b_0$ exceed $z_{j+1}$, counted with multiplicity. Hence
$\tau(b_0)\le \tau(b)2^{2t_j}$. In the remaining case $j=J$ we have
$t_J\gg_A\log X$, so the elementary bound $\tau(m)=X^{o(1)}$ suffices.
This proves \eqref{eq:tilt}. In particular the constant in this estimate
is uniform in the cutoff $W$.

\subsection{The inert primes}
For all $j\ge0$ put $I_j=\{p\in\mathcal M:\chi_2(p)=-1,\
z_{j+1}<p\le z_j\}$, using the same formula for $z_j$ beyond $J$.
Let
\[
V_j(m)=\sum_{\substack{S\subseteq I_j\\|S|\le2j+2}}
(-1)^{|S|}\prod_{p\in S}\big(\one_{p\mid m}-\one_{p^2\mid m}\big),
\qquad \nu(m)=U(m)\prod_{j\ge0} V_j(m).
\]
As in the sieve of Section~\ref{sec:three}, $V_j$ is the even
inclusion-exclusion upper bound for avoiding the events
$p\parallel m$. In particular it is nonnegative, and is exactly one
if all these events fail. Thus for $1\le m\le X$
\begin{equation}\label{eq:nu}
\rho_{\mathcal M}(m)\le\nu(m),\qquad
\nu(m)=\sum_{d\le X^{18\epsilon}}c_d\one_{d\mid m},
\qquad |c_d|\ll X^{2\epsilon/100}.
\end{equation}
Indeed the inert part has level at most
$X^{2\epsilon\sum_{j\ge0}(2j+2)2^{-j}}=X^{16\epsilon}$
and coefficients of absolute value at most one. The split and inert
supports are disjoint. The divisor formula defines $\nu$ for all integers,
including zero, and is nonnegative on them.

\subsection{The mean and the arithmetic factor}
Put
\[
\mathcal B(\mathcal M)=
\prod_{\substack{p\in\mathcal M\\\chi_2(p)=1}}(1+g_p)
\prod_{\substack{p\in\mathcal M\\\chi_2(p)=-1}}(1-g_p).
\]
Let $\mu$ be the expectation of $\nu$ under the independent local laws.
We have
\begin{equation}\label{eq:mean}
0\le \mu\ll\mathcal B(\mathcal M).
\end{equation}
Indeed at a split prime used by $U_j$, the unrestricted Euler factor is
$1+p^{a_j}g_p+O_A(p^{-2})$, since $p^{a_j}\le e^A$ and $a_j\le1/100$.
The extra cost is bounded uniformly in $j$ by
\[
\sum_{p\le z_j}(p^{a_j}-1)/p
\ll_A (\log z_j)^{-1}\sum_{p\le z_j}(\log p)/p\ll_A 1 .
\]
The $d$ cutoff only decreases this mean. For the inert block put
$s_p=g_p-g(p^2)$. Since $\sum_{I_j}s_p\le C$ uniformly,
\[
0\le\E V_j-\prod_{p\in I_j}(1-s_p)\le C^{2j+3}/(2j+3)! .
\]
Each product is bounded below by an absolute positive constant.
The relative errors are summable and $s_p=g_p+O(p^{-2})$.
This proves \eqref{eq:mean} by independence.

By the same prime sum as in \eqref{eq:Hmean},
\begin{equation}\label{eq:B}
\mathcal B(\mathcal M)\asymp_Q
\left(\frac{\log N}{\log W}\right)^\sigma
\end{equation}
for fixed $W$ and sufficiently large $N$. There are at most
$1/\epsilon$ factors above $Z$ with multiplicity. Consequently
\begin{equation}\label{eq:maj}
\rho(m)\ll H_\infty(m)\nu(m)\qquad (1\le m\le X).
\end{equation}

\subsection{Removal by Cauchy--Schwarz}
Let $\mathcal R_N=[-C N,C N]^2$ in our fixed integral coordinates
on $\OO$, with $C$ fixed. The box may be enlarged by a fixed factor.
We abbreviate $\mathcal B(\mathcal M)$ to $\mathcal B$.

\begin{lem}\label{lem:remove}
Let $G$ be a product of at most four $1$-bounded functions of fixed
integral linear forms in $u$. Each form must have an integral kernel
direction $v_i$ with $F(v_i)\ne0$. Take $W$ larger than all the prime
divisors of these nonzero integers. Let $b$ be a nonnegative periodic
weight on $\OO$ of fixed period supported on primes at most $W$.
Then
\begin{equation}\label{eq:remove}
\left|\sum_{u\in\OO\cap\mathcal R_N} b(u)(\nu(F(u))-\mu)G(u)\right|
\ll_{F,C,\mathbf v} \mathcal B N^2\ang b\,(W^{-1/16}+o(1)).
\end{equation}
Here $\ang b$ is the period mean. The $o(1)$ may depend on all
fixed parameters. The empty product is allowed.
\end{lem}

\begin{proof}
Work on one class $u=b_0+qt$ of the period $q$.
Put $M=N/q$, $H=\lfloor M/(10+10\sum_i|v_i|)\rfloor$.
Let $G_0(t)=\nu(F(b_0+qt))-\mu$ on the box in $t$, and zero outside it.
For $1\le r\le4$ forms, successive Cauchy--Schwarz bounds the $2^r$-th power of
the absolute correlation on this class normalised by $M^2$, up to a
constant depending on the box and the directions, by
\begin{equation}\label{eq:cube}
\frac1{M^2}\sum_{t\in\Z^2}\E_{h_i,h_i'\in[H]}
\prod_{\omega\in\{0,1\}^r}
G_0\left(t+\sum_i\omega_i(h_i-h_i')v_i\right).
\end{equation}
Indeed average over the shift $h_i v_i$, remove the invariant
factor and its previous translates by Cauchy--Schwarz, expand and
translate back by $h_i' v_i$. All displacements are $O(M)$ and
at each step the points under consideration occupy a box of area
$O_C(M^2)$. The centred weight is real.

For any subset of $s\le16$ vertices the joint mean of the uncentred
weights, with all variables in \eqref{eq:cube} independently Haar at
the primes of $\mathcal M$, is
\begin{equation}\label{eq:mixed}
\mu^s+O_Q(\mathcal B^s/W).
\end{equation}
Each vertex separately has the distribution in \eqref{eq:g}.
For two distinct vertices choose an index in which they differ and
fix all variables except $h_i$. One vertex is fixed, the other has
leading coefficient $q^2F(v_i)$ in its norm polynomial in $h_i$, a
unit at $p\in\mathcal M$. Thus the simultaneous divisibility
probability is at most $2g_p/p$.

To check the effect of truncation, expand the $s$ copies of $U$
and fix their indices $j_1,\ldots,j_s$. At each split prime record
the vector indexed by $e_1,\ldots,e_s\ge0$ of the probabilities
of simultaneous divisibility by the respective $p^{e_i}$,
multiplied by $p^{\sum_i a_{j_i}e_i}$ and omitting inadmissible
entries. Its $\ell^1$ distance from the vector for independent
vertices is $O_A(p^{-2})$. Indeed terms with at most one positive
exponent agree. For maximum exponent one use the preceding pair
bound and $p^{a_{j_i}}\le e^A$ at active primes. For maximum $h\ge2$
the sum at that height for either vector is
\[
\ll (h+1)^{s+1}p^{-h}e^{2sA}p^{s(h-2)/100}
\]
by \eqref{eq:g}. This sums to $O_A(p^{-2})$. The product of the
larger local norms is $\ll_A\prod_{p\in\mathcal M,\,\chi_2(p)=1}
(1+g_p)^s$ by the calculation of \eqref{eq:mean}.
The restrictions on the divisor sizes merely select entries of the
product of the local arrays. Telescoping the replacements thus costs $O_A(1/W)$
times the displayed product bound. The scalar coefficients in $U$
have bounded sum.

In each inert block use the vectors indexed by subsets of vertices
for the events of exact valuation one. The difference in $\ell^1$
is $O(p^{-2})$ and the norms are $1+O(1/p)$. Their product of norms
is bounded within a block. The Bonferroni expansion uses coefficients
of absolute value at most one, so the block mean differs from
$(\E V_j)^s$ by $O(\sum_{p\in I_j}p^{-2})$. This is also a relative
bound up to a constant by the positive lower bound for $\E V_j$.
Independence across blocks and \eqref{eq:mean} give \eqref{eq:mixed}.

In \eqref{eq:cube} the simultaneous box conditions form a polytope
with boundedly many faces, in a box of side lengths comparable to
$M$ for fixed directions. Expand each subset of uncentred weights
by \eqref{eq:nu}. The number of divisor tuples and each resulting
period are at most $X^{18s\epsilon}$ and the coefficients are
$O(X^{2s\epsilon/100})$. Tiling by period boxes gives normalised
error $O_{C,\mathbf v}(X^{18s\epsilon}/M)$ per tuple before its
coefficient, by bounding the boundary layer. Since $s\le16$ and
$M\asymp_q X^{1/2}$ the combined error is $o(1)$ even after multiplying
by any fixed power of $\log X$. The local means are multiplied by
the same normalised volume for all subsets. Expanding the centred
product cancels the main terms and leaves
$O_{Q,C,\mathbf v}(\mathcal B^{2^r}/W)+o(1)$.
Take roots and sum over the $q^2$ classes with their nonnegative
weights. For the empty product the first moment follows by the same
tiling argument directly.
\end{proof}

\subsection{Truncating the low primes}
We record that for any $0\le J_0\le1$ supported on
$u\in\mathcal R_N$ with $1\le F(u)\le X$,
\begin{align}
\sum_u\rho(F(u))J_0(u)
&\ll\sum_{u\in\mathcal R_N\cap\OO} H_Y(F(u))\nu(F(u))J_0(u)
\nonumber\\[-2pt]
&\quad + O_W(Y^{-1/2}\wgt(N))+o_W(N^2).\label{eq:trunc}
\end{align}
Indeed the part of $F(u)$ supported on the positive divisor primes
of $H_\infty$ either is $\le X^\epsilon$ or has a divisor from
these primes in $(X^\epsilon,WX^\epsilon]$, by taking a prefix of
its factors. In the latter case the number of points is
$O_W(N^2 X^{-\epsilon/2})$ by counting residue classes and the
Rankin estimate of \eqref{eq:Hmean}. Each costs $N^{o(1)}$.
In the former case use \eqref{eq:maj} with $H_{X^\epsilon}$.
For its divisor tail $Y<d\le X^\epsilon$ omit the inert low-prime
factors and sum against $\nu$ on the whole box. The complete means
multiply by coprimality, giving $O_W(N^2Y^{-1/2}\mathcal B)$.
The tiling errors are negligible as above, with at most $X^{19\epsilon}$
tuples of period at most $X^{19\epsilon}$. This proves \eqref{eq:trunc}.
In particular, by fixing $W,Y$ and using Lemma~\ref{lem:remove}
with $G=1$ we obtain
\begin{equation}\label{eq:upper}
\sum_{u\in\mathcal R_N,\ 1\le F(u)\le X}\rho(F(u))\ll_Q\wgt(N)
\end{equation}
for a fixed box constant depending only on $Q$. This also proves
the required upper bound for the total count.

\section{Averaging the norm-preserving transformations}\label{sec:rot}
Let $l_1,l_2$ be the two rational linear forms on $E$ such that
$u=a l_1(u)+T l_2(u)$. Extend the inputs by zero also at nonintegers.
Write $f(u)=f_1(l_1(u))f_2(l_2(u))$ for the chosen pair.
Thus integrality in the original lattice is enforced even when working
on all of $\OO$. The other pair contributes a weight $w(m)$ depending
only on $m$, supported on $1\le m\le X$, with $|w(m)|\ll\rho(m)$.
The original sum is $\sum_{u\in\OO}w(F(u)) f(u)$.

\subsection{Selecting the primes}
Let $Q_0$ be a large fixed cutoff, and take $W\ge Q_0$.
Call a prime eligible if $p\notin S$, $p\le Q_0$ and
$\chi_1(p)=\chi_2(p)=1$. Select the first $k$ eligible primes
with $p\parallel m$, and let $D$ be their product.
Call $m$ bad if there are too few. Otherwise call it good.
Throughout this section take
\[
k=\begin{cases}
\lfloor\frac12\log\log Q_0\rfloor&\text{if $E$ is a field},\\
\lfloor\frac74\log\log Q_0\rfloor&\text{if $E=\Q\times\Q$},
\end{cases}
\qquad K=2^k .
\]
The finite local law weighted proportionally to $H_\infty(F(u))$
still has independent primes. At each eligible prime the probability
of $p\parallel F(u)$ is
\[
\frac{4(1-1/p)^2/p}{1+2/p+O(p^{-2})}=4/p+O(p^{-2}).
\]
For two distinct quadratic fields the eligible primes have reciprocal
sum $\tfrac14\log\log Q_0+O_Q(1)$, by expanding
$(1+\chi_1)(1+\chi_2)/4$ and using Mertens' theorem in progressions.
For equal fields or split $E$ the factor $1/4$ becomes $1/2$.
The variance is $O_Q(\log\log Q_0)$. Thus by Chebyshev,
\begin{equation}\label{eq:exception}
\ang{H_\infty(F(u))\one_{F(u)\ {\rm bad}}}
\ll_Q(\log W)^\sigma\eta(Q_0),\qquad \eta(Q_0)\longrightarrow0.
\end{equation}

\subsection{From congruences to bounded transformations}
At each $p\mid D$, the norm is a product of two coordinates
modulo $p$. Choose one to vanish. The $K=2^k$ choices over all
these primes give $K$ sublattices $\fraka$ of index $D$ in $\OO$.
For example, in the field coordinates the lattice is
\[
X+rY\equiv0\pmod D,\qquad r^2\equiv t\pmod D
\]
for the root $r$ selected by the choices. When $F(u)$ selects $D$,
the point $u$ belongs to exactly one such lattice, since both factors
cannot vanish at a prime of exact valuation one.

We group the lattices into classes $\mathcal J$. Within each class
choose a reference $\fraka_0$. We want multipliers satisfying
\begin{equation}\label{eq:rot}
\lambda_{\fraka}\fraka_0=\fraka,\qquad
\Nm\lambda_{\fraka}=1,\qquad
\|\lambda_{\fraka}^{\pm1}\|\ll_Q1,
\end{equation}
where the last bounds are on the two multiplication matrices.
The reference multiplier is one. Here are the two constructions.

\paragraph{Product coordinates.}
The lattices are $d\Z\times(D/d)\Z$ for $d\mid D$.
Group the divisors by $2^j\le d<2^{j+1}$. For reference divisor
$d_0$ take $(d/d_0,d_0/d)$. Both ratios are at most two.

\paragraph{Field coordinates.}
By pigeonholing more than $D$ points in a square of side
$\lceil\sqrt D\rceil$ modulo $\fraka$, their differences give
a nonzero $v=h+k'T\in\fraka$ with $|h|,|k'|\ll\sqrt D$.
Its norm is $jD$ for a nonzero signed integer $j=O_Q(1)$.
Let
\[
M_v=\begin{pmatrix}h&tk'\\ k'&h\end{pmatrix}
\]
denote multiplication by $v$. Both columns belong to $\fraka$,
since substituting $T=r$ modulo $D$ respects multiplication.
The determinant is $jD$, so
\[
\Z^2\subseteq M_v^{-1}\fraka\subseteq |j|^{-1}\Z^2 .
\]
Indeed the first inclusion has index $|j|$, so every coset is
killed by $|j|$. For each $j$ there are only finitely many
intermediate lattices, independently of $D$. Group by $j$ and
the intermediate lattice. Then $M_v M_{v_0}^{-1}$ maps the
reference lattice onto $\fraka$ and has determinant one.
It and its inverse are bounded, since $M_v$ has entries
$O(\sqrt D)$ and $M_{v_0}^{-1}$ has entries $O(1/\sqrt D)$.
This proves \eqref{eq:rot} with a bounded number of classes.

Consequently in either case, writing $J_D$ for the number of classes,
\begin{equation}\label{eq:classes}
\max_D J_D/K=o_{Q_0\to\infty}(1).
\end{equation}
In the split case this follows from $J_D\le1+\log_2 D\le1+k\log_2 Q_0$
and $(7/4)\log2>1$.

On $u\in\fraka_0$ with $F(u)$ selecting $D$ let
\[
R_{D,\mathcal J}(u)=\frac1{K_\mathcal J}
\sum_{\fraka\in\mathcal J} f(\lambda_{\fraka}u),
\qquad K_\mathcal J=|\mathcal J|.
\]
The change of variables in \eqref{eq:rot} gives an exact regrouping
of the sum on good norms as
\[
\sum_{D,\mathcal J} K_\mathcal J
\sum_{\substack{u\in\fraka_0\\ F(u)\ {\rm selects}\ D}}
w(F(u))R_{D,\mathcal J}(u).
\]
No positivity or integrality condition is lost because of the zero
extensions. The supports of all summands lie in one box $\mathcal R_N$
by the uniform archimedean bounds. The multiplier matrices are rational
and fixed when $Q_0$ is fixed.

For distinct lattices in a class the resulting four forms
$l_i(\lambda_{\fraka}u),l_i(\lambda_{\fraka'}u)$, $i=1,2$, are
pairwise nonproportional. Indeed in the basis $1,T$ multiplication
by the quotient $\alpha+\beta T$ has diagonal entries $\alpha$ and
off-diagonal entries $\beta,-ab\beta$. A zero entry would force
the quotient to be rational or purely in the $T$ direction. Its
norm is one. In the first case it is $\pm1$, and in the second
its square is $-1$. At each $p\mid D$ both possibilities give
multiplication by a unit in each of the two split coordinates.
Indeed in the second case $ab\beta^2=1$ and $p\nmid ab$.
Such a map cannot change which coordinate vanishes. This contradicts
the two lattices having different choices at some prime.
Each kernel has nonzero norm on its nonzero vectors since the
corresponding axes do and the multipliers preserve $F$.

\subsection{The local mass identity}
Define the periodic weights
\[
b_{D,\mathcal J}(u)=\one_{u\in\fraka_0}
\one_{F(u)\ {\rm selects}\ D}\,H_Y(F(u)).
\]
They have periods supported on primes at most $W$. The selection
rule uses only residues modulo $p^2$ at eligible primes. On the
product of the local rings at $p\le W$ we have
\begin{equation}\label{eq:identity}
\sum_{D,\mathcal J} K_\mathcal J\ang{b_{D,\mathcal J}}
=\ang{H_Y(F(u))\one_{F(u)\ {\rm good}}}\ll_Q(\log W)^\sigma .
\end{equation}
In fact each multiplier is an isomorphism of the corresponding
local lattices and preserves volume by its determinant one.
The images of the reference domains therefore have the same mass
within a class. They partition the good set. Within any fixed $D$
the mass per lattice is also independent of the class. Indeed one can
interchange the two split coordinates at any of the primes of $D$,
preserving the norm and Haar measure. In particular
\begin{equation}\label{eq:diag}
\sum_{D,\mathcal J}\ang{b_{D,\mathcal J}}
\le \left(\max_D J_D/K\right)
\sum_{D,\mathcal J} K_\mathcal J\ang{b_{D,\mathcal J}} .
\end{equation}

\subsection{The off-diagonal and conclusion}
For a fixed product $G$ on the four nonproportional forms just
described, using both inputs and their conjugates, we have
\begin{equation}\label{eq:lin}
\sum_{u\in\mathcal R_N\cap\OO} b_{D,\mathcal J}(u)G(u)=o(N^2)
\end{equation}
if one chosen input has vanishing interval $U^3$ norm.
Take the first pair as coordinates, writing
\[
(s_1,s_2)=(l_1(\lambda_{\fraka}u),l_2(\lambda_{\fraka}u)).
\]
The supports impose
$s_1,s_2\in[N]$, and the inverse image of this whole square lies
in the chosen box by \eqref{eq:rot}. Since the inverse matrix is
rational, the condition $u\in\OO$ and the weight $b_{D,\mathcal J}$
give a fixed periodic weight on $(s_1,s_2)$, set to zero whenever
$u$ is nonintegral. Expand it as a finite sum of products of residue
class indicators and absorb them into the first two functions.

The other two arguments are rational forms $L_i(s_1,s_2)/q$
with integral $L_i$. Use $g_i(n)=f_i(n/q)$ on $q\Z$, zero elsewhere,
with conjugation as required. In this second pair one of the
functions still has small norm, since dilation of integer cubes gives
$\|g_i\|_{U^3[qN]}\ll_q\|f_i\|_{U^3[N]}$.
Embed the sum in $(\Z/l\Z)^2$ with $l\asymp N$ sufficiently large
to avoid wraparound on the second pair for $s_1,s_2\in[N]$ and
with $l>10qN$. Take $l$ congruent to one modulo the product of the
absolute pair determinants of our four integral forms.
The determinants are then units.

For each of the other three forms $as_1+bs_2$ in turn, average
over a shift by $h(b,-a)$ with $h$ uniform modulo $l$, and use
Cauchy--Schwarz to remove the factor invariant under this shift.
The increment in the chosen form is a unit times $h$. After three
steps the eighth power of the normalised average is bounded by
the cube average for the chosen $g_i$. Indeed each increment is
independent uniform and so is the initial value. This proves
\eqref{eq:lin}.

On bad norms use \eqref{eq:trunc} and Lemma~\ref{lem:remove} with
$G=1$. By \eqref{eq:B} and \eqref{eq:exception} the resulting
normalised cost is $\ll_Q\eta(Q_0)+O_W(Y^{-1/2})+o(1)$.
On good norms, take absolute values after regrouping and apply
\eqref{eq:trunc} to each class. Extend by positivity over the box.
Up to constants the resulting contribution before normalisation is
\[
\sum_{D,\mathcal J}K_\mathcal J\sum_{u\in\mathcal R_N\cap\OO}
b_{D,\mathcal J}(u)\nu(F(u))|R_{D,\mathcal J}(u)|,
\]
with normalised truncation error $O_{Q_0,W}(Y^{-1/2})+o(1)$.
Use Cauchy--Schwarz with the displayed positive measure. Its mass
divided by $\wgt(N)$ is $O_Q(1)+O_{Q_0}(W^{-1/16})+o(1)$ by
\eqref{eq:identity}, Lemma~\ref{lem:remove} and \eqref{eq:B}.
In the second moment expand the square. On the diagonal the
fraction $1/K_\mathcal J$ costs
$O_Q(\max_D J_D/K)+O_{Q_0}(W^{-1/16})+o(1)$ by \eqref{eq:diag}.
On each off-diagonal use Lemma~\ref{lem:remove} followed by
\eqref{eq:lin}. Since $\mu\ll\mathcal B$, together these terms cost
$O_{Q_0}(W^{-1/16})+o(1)$ on the same scale. First choose $Q_0$
large, then $W$ sufficiently large for all the fixed directions
and errors, then $Y$ large, and finally $N$ large.
This proves Proposition~\ref{pr:cont}. \hfill$\square$

\section{Approximation by least squares}\label{sec:approx}

It remains to prove Proposition~\ref{pr:bridge} using the uniformity
estimate just established. We first give an explicit description of
the sequences used in the approximation. The only group calculation
needed later is the multiplication displayed below.

\subsection{A coordinate description of the inverse theorem}
For $x,y\in\R^d$ write
$(x\wedge y)_{ij}=x_i y_j-x_j y_i$ for $1\le i<j\le d$.
On $G_d=\R^d\times\R^{\binom d2}$ use the rule
\[
(x,z)*(y,w)=(x+y,z+w+x\wedge y).
\]
Bilinearity gives associativity and $(x,z)^{-1}=(-x,-z)$.
In particular the $n$th power of a vector $A$ is simply $nA$.
Identify points differing by right multiplication by an integer
pair. Write $\Lambda_d$ for these integer pairs, $X_d=G_d/\Lambda_d$
and $[A]=A\Lambda_d$. One reduces $x$ into the unit cube first,
including the correction to $z$, and then reduces $z$ modulo one.
This gives a compact quotient with uniform measure represented by
Lebesgue measure in the half-open unit cube, since translations have
Jacobian one. Fix a smooth metric on each quotient. Take $X_0$
to be a point. In particular $X_1$ is just a circle.

\paragraph{Input 1.}
For $\epsilon>0$, if $f:[N]\to[-1,1]$ has
$\|f\|_{U^3[N]}\ge\epsilon$, there are $d\ll_\epsilon1$,
$A\in G_d$ and $F:X_d\to[-1,1]$ of Lipschitz constant
$O_\epsilon(1)$ such that
\begin{equation}\label{eq:inv}
\E_{n\le N} f(n) F([nA])\ge c(\epsilon)>0 .
\end{equation}
This is the Green--Tao inverse theorem \cite{GTinv}, in the
interval formulation $\mathrm{GI}(2)$ of \cite[\S1]{GTZ}.

\paragraph{Why these coordinates suffice.}
We include the translation from the usual statement so that the
rest of the proof can use \eqref{eq:inv} directly. The inverse
theorem gives a finite list of connected simply connected two-step
groups with cocompact lattices $G/\Gamma$, and tests on $g^n x\Gamma$.
Take $x$ in a fixed compact set. Absorb left translation by $x$ into
the test, using $g^nx=x(x^{-1}gx)^n$. A constant rotation followed
by taking the real part makes the correlation real and positive.

Choose a basis $X_1',\ldots,X_d'$ of the Lie algebra from logarithms
of lattice elements. Such logarithms span modulo the commutator by
compactness, and their brackets are logarithms of lattice commutators,
so they span the whole algebra. The map
\[
(y,w)\longmapsto\exp\left(2\sum_i y_i X_i'
+2\sum_{i<j}w_{ij}[X_i',X_j']\right)
\]
is an onto homomorphism by the two-step product formula
$U*V=U+V+[U,V]/2$ in exponential coordinates. It takes integer pairs
into $\Gamma$, as is seen by multiplying the powers
$\exp(2y_iX_i')$ and correcting by integral powers of commutators.
We may therefore lift the generator and pull the test back to $X_d$.
All the maps on compact quotients have bounded Lipschitz constants
for the finite list in question. This proves the claimed formulation.

\subsection{Simultaneous approximants}
Use a vector of all $r+s$ inputs, denoted by $f_N$. Its values
lie in the compact convex set
\[
K=\{(b_1,\ldots,b_{r+s})\in[0,1]^{r+s}:\textstyle\sum_{i\le r}b_i=1\}.
\]
The reason for approximating the whole vector is that every
approximant then remains a partition of unity in the colour entries.

At stage $j$ allow all functions $b(n)=F([nA])$ with $d\le j$
and $F:X_d\to K$ of Lipschitz constant at most $j$. The classes
are nested. A pair of tests of bounded complexity can be evaluated
jointly on a single $X_{d_1+d_2}$ by keeping the two blocks of
coordinates and discarding the cross terms. The block projections
are smooth maps on the compact quotients. Thus the midpoint of any
two tests from fixed stages belongs to some fixed later stage.
The same is true of adding a bounded multiple of a scalar test in
one coordinate and projecting to the nearest point in $K$, since
nearest-point projection to a closed convex set is $1$-Lipschitz.

Let $E_{j,N}$ be the infimum of $\E_{n\le N}|f_N(n)-b(n)|^2$ at
stage $j$, with Euclidean length, and choose $b_{j,N}$ within
$1/N$ of the infimum in squared error. By successive subsequences
and then the diagonal subsequence, for every $j$ we may suppose
$E_{j,N}\to E_j$, and that the dimension of $b_{j,N}$ is eventually
fixed. We may also suppose the original input means converge.
Write $E=\lim_j E_j$, which exists by monotonicity. We claim
\begin{align}
\limsup_{N\to\infty}\E_{n\le N}|b_{j,N}(n)-b_{l,N}(n)|^2
&\le 2E_j+2E_l-4E,\label{eq:cauchy}\\
\lim_{j\to\infty}\limsup_{N\to\infty}
\max_\lambda\|f_{\lambda,N}-b_{\lambda,j,N}\|_{U^3[N]}&=0 .
\label{eq:regular}
\end{align}
For \eqref{eq:cauchy}, the squared error of the midpoint is the
mean of the two errors minus one quarter of the squared distance.
Its limiting lower bound is at least $E$.

For \eqref{eq:regular}, suppose a coordinate residual has norm at
least $\epsilon$ for infinitely many $N$ at a fixed stage $j$.
Use \eqref{eq:inv} on those $N$ to obtain a scalar test $\phi_N$
correlating by at least $c=c(\epsilon)$. Adding $c\phi_N$ in this
coordinate decreases squared error by at least $2c^2-c^2=c^2$.
Projection back to $K$ cannot increase distance to $f_N(n)$.
Since the resulting tests belong to a fixed stage depending only
on $j,\epsilon$, we get $E\le E_j-c^2$. This is impossible for
all sufficiently large $j$. The identical argument with the constant
test $1$ or $-1$ shows that the mean errors in each coordinate tend
to zero in the same iterated limit.

For any four labels, by telescoping and Proposition~\ref{pr:cont},
\begin{equation}\label{eq:transfer}
\lim_{j\to\infty}\limsup_{N\to\infty}
\left|T_N(f_{\lambda_1,N},\ldots,f_{\lambda_4,N})
-T_N(b_{\lambda_1,j,N},\ldots,b_{\lambda_4,j,N})\right|=0 .
\end{equation}
Indeed for any tolerance, that proposition gives a fixed norm
threshold valid for all sufficiently large $N$ and all other
$1$-bounded inputs, by contradiction along a sequence.
All our conclusions persist on further subsequences.

\section{Why only ordinary square phases survive}\label{sec:nil}

In Section~\ref{sec:circle} a single irrational frequency sufficed.
Here the frequencies can change with $N$. A typical difficulty is
that $\beta_N n^2$ looks like a function of $n/N$ if
$\beta_N=O(N^{-2})$, and like a periodic function plus such a
function if $\beta_N$ is that close to a rational of fixed denominator.
We separate precisely these possibilities before invoking any
equidistribution result.

\subsection{Choosing frequencies by subsequences}
Given countably many real sequences and $a=1$ or $2$, take a diagonal
subsequence on which
\[
N^a\{\xi_N\}_{\rm c}
\]
has a limit in $[-\infty,\infty]$ for every finite rational linear
combination $\xi_N$ of them. Here $\{x\}_{\rm c}$ is the representative
of $x\bmod1$ in $[-1/2,1/2)$. Call a combination slow at degree $a$
if for some fixed $q\ge1$ the limit for $q\xi_N$ is finite. Equivalently
\[
\xi_N=r_N+s_N/N^a,\qquad r_N\in q^{-1}\Z,\qquad s_N\to s\in\R .
\]
These combinations form a rational vector subspace. Choose a basis
modulo this subspace, successively retaining a sequence whenever it
adds a new direction. The representatives $\xi_{\ell,N}$ satisfy
\begin{equation}\label{eq:irr}
N^a\left\|\textstyle\sum_\ell m_\ell\xi_{\ell,N}\right\|_{\R/\Z}
\longrightarrow\infty
\end{equation}
for every nonzero finitely supported rational vector $m$. Indeed the
signed limit exists, and if finite it would give a dependence.
These properties persist on all further subsequences.

\subsection{The calculation in coordinates}
Apply the degree-one procedure to the entries of the generators of
all $b_{j,N}$, choosing a basis separately within each $j$ after the
common extraction. Fix $j$ temporarily and write $b_{j,N}=F_N([nA_N])$
on $X_d$. In ordinary vector addition we have
\[
A_N=S_N/N+M\xi_N+R_N,\qquad
S_N\to S,\qquad qR_N\text{ integral},
\]
where $M$ is a fixed rational matrix and $q$ is fixed. By dividing
the basis frequencies by a fixed integer we may take all entries of
$M$ divisible by $q$. This preserves \eqref{eq:irr}. Write
$M=(U,V)$ in the sense that $M y=(Uy,Vy)$. For $b$ columns of $M$
the map
\[
\Phi:G_b\to G_d,\qquad
\Phi(y,w)=(Uy,Vy+(\wedge^2 U)w)
\]
respects multiplication. Here the linear map $\wedge^2 U$ is given
by the two-rowed minors, so that
$(\wedge^2 U)(y\wedge y')=Uy\wedge Uy'$.

Put $t=n/N$. For some vector $C_N$ we have the exact identity
\begin{equation}\label{eq:factor}
nA_N=(tS_N)*\Phi(n\xi_N,0)*(0,n^2C_N)*(nR_N).
\end{equation}
Indeed multiplying the three noncentral factors adds only the
three pairwise wedge products of their first coordinates, each
homogeneous quadratic in $n$. Take $C_N$ to be the negative of their
sum at $n=1$. This is the source of ordinary square phases even for
a test originally evaluated at a linear orbit.

Now apply the degree-two procedure jointly to all coordinates of
all the $C_N$ for the countably many stages. Write the common basis
as $(\beta_{\ell,N})_{\ell\in\mathcal L}$. In each fixed stage this gives
\[
C_N=S_N'/N^2+M'\beta_N+R'_N,\qquad
S_N'\to S',\qquad q'R_N'\text{ integral},
\]
with $M'$ rational using finitely many columns and $q'$ fixed.
Use this $\mathcal L$ in the space $H$ of Section~\ref{sec:bridge} and put
\[
h_N(n)_{\ell,k}=\beta_{\ell,N}n^2/k!\bmod1 .
\]
For $k!$ clearing the denominators of $M'$, the central term
$n^2 M'\beta_N$ modulo one is the integral matrix $k!M'$ applied
to the corresponding coordinates at level $k$.

The rational factor on the right is now
$r_N(n)=(nR_N)*(0,n^2R_N')$. It has a fixed period modulo the lattice
and takes only finitely many cosets as $n,N$ vary. Indeed the first
and second coordinates have bounded denominators. Reduction of the
first coordinate into the unit cube gives a correction of bounded
denominator in the second. A multiple of $qq'$ is a period, since
the first coordinates at two arguments are proportional and their
wedge product vanishes. Pass to a subsequence on which the finite
table of cosets is fixed. The factor $\Phi(y,w)$ in \eqref{eq:factor}
can be read on $X_b$ even with this rational term on the right.
For $\gamma\in\Lambda_b$, $\Phi(\gamma)$ has integral coordinates
with first coordinates divisible by $q$. Conjugation by $r_N(n)$
changes its second coordinates by twice a wedge product with the
first coordinates of $nR_N$, hence by integers. This proves the
required invariance under change of representative.

The tests $F_N$ for fixed $j$ have a uniformly convergent subsequence
by their common Lipschitz bound on a compact space. Doing all this
diagonally for the stages gives
\begin{equation}\label{eq:normal}
b_{j,N}(n)=\mathcal F_j\big(n/N,n\bmod q_j,h_N(n),
[(n\xi_{j,N},0)]\big)+o(1)
\end{equation}
uniformly on $[N]$, with $\mathcal F_j$ continuous and $K$-valued.
Indeed its four arguments give, respectively, the left factor
$tS*(0,t^2 S')$, the right coset table of period $q_j$, the central
angles and the middle factor $\Phi$. Integer changes of the central
angles have no effect. Continuity on the compact parameter spaces
gives uniformity of the error. Only a finite projection of $H$ is
used for each $j$. Denote the last space $X_b$ at stage $j$ by $Z_j$.

\subsection{The one-variable equidistribution input}

\paragraph{Input 2.}
Work on a fixed finite product of spaces $X_b$ and a torus.
Consider an orbit on an interval of $M$ consecutive integers,
with ordinary polynomial first coordinates of degree at most $a$,
second coordinates and torus coordinates of degree at most $2a$,
where $a=1$ or $2$. If the average of a fixed Lipschitz test differs
from its uniform integral by at least a fixed positive amount, then
some nonzero bounded integer combination of the first coordinates
and torus coordinates has the following property. After translating
the interval to $[M]$, write the combination as
$\sum_{i=0}^{2a}\alpha_i\binom ni$. Then
\begin{equation}\label{eq:leib}
M^i\|\alpha_i\|_{\R/\Z}\ll1\qquad(1\le i\le2a).
\end{equation}
All bounds depend only on the fixed spaces, test and discrepancy.
In particular the coefficient at any given top degree, multiplied
by its factorial, satisfies this estimate if there are no higher
terms. There is no assertion about the constant coefficient.

This is the one-parameter quantitative Leibman theorem of Green and
Tao \cite[Thm.~2.9]{GTorb}. To check the formulation, take the full
group through level $a$, the second coordinates and the extra torus
through level $2a$, and the identity thereafter. The group law shows
that a difference lowers the ordinary degree bounds by at least one
in each block. In the second block the extra term is a wedge of a
first coordinate with its difference. Thus the orbit is polynomial
for this filtration. The commutators span the second coordinates,
so the horizontal characters are exactly the stated integer
combinations. The filtration and the integer lattice are rational
and fixed. One may decrease the discrepancy threshold to meet the
rationality requirement on the basis in the quoted theorem.

\subsection{One argument and four arguments}
For uniform $n\in[N]$, the four arguments in \eqref{eq:normal}
converge in distribution to independent uniform points, with any
fixed enlargement of the residue modulus and of the finite projection
of $H$. Indeed on a fixed progression in a macroscopic interval,
a character nonzero on the angle torus has a degree-two coefficient
contradicting \eqref{eq:irr} by \eqref{eq:leib}. Otherwise its
degree-one coefficient does so. We use only finitely many possible
characters for each fixed discrepancy, and the common difference of
the progression is fixed. Subdivision proves the assertion including
the real coordinate.

Average $\mathcal F_j$ over $Z_j$ to obtain a continuous $K$-valued
function $B_j$ on $Y$, reading the prescribed residue from $\whZ$.
For every continuous vector test $\psi$ on $Y$, we have
\[
\lim_{N\to\infty}\E_{n\le N} b_{j,N}(n)
\cdot\psi(n/N,n,h_N(n))=\int_Y B_j\cdot\psi\,d\mu_Y .
\]
Here $n$ in the middle denotes its compatible residues. Use finite
projections first and then uniform approximation. Subtract two such
identities, take $\psi=B_j-B_l$ and apply Cauchy--Schwarz to obtain
\[
\|B_j-B_l\|_{L^2(Y)}^2
\le\limsup_{N\to\infty}\E_{n\le N}|b_{j,N}(n)-b_{l,N}(n)|^2 .
\]
Thus by \eqref{eq:cauchy}, $B_j$ converges in $L^2$ to a function
$B=(B_\lambda)_\lambda$ with values almost everywhere in $K$.
Constant tests and the mean-error estimate in Section~\ref{sec:approx}
give \eqref{eq:cover}. No joint equidistribution of two different
approximations at the same integer has been assumed.

For a fixed sample, fixed stage $j$ and labels $\lambda_i$, we now
prove the identity
\begin{equation}\label{eq:limitmodel}
\lim_{N\to\infty}\E_{\rm sample}
\prod_i b_{\lambda_i,j,N}\big(dP_i(u,v)\big)
=\E\prod_i B_{\lambda_i,j}(Y_i),
\end{equation}
where $B_{\lambda,j}$ denotes a coordinate of $B_j$ and $Y_i$ is
as in \eqref{eq:points}. Project $H$ to the finitely many strings
needed, all at one common level. Write their number as $m$ and put
$c_i'=c_i/\gcd(c_1,c_2,c_3,c_4)$. For the last two arguments in
\eqref{eq:normal}, in the order of quotient spaces followed by angles,
we expect the uniform law on
\[
Z_j^4\ \times\
\left\{(z_i)\in(\T^m)^4:\textstyle\sum_i c_i'z_i=0\right\}.
\]
The last factor is a torus. Complete the primitive row $(c_i')$ to
a unimodular integral matrix by the Euclidean algorithm. The same
change of coordinates on $H^4$ shows that $H_Q$ projects onto this
torus with uniform law, since multiplication by the common gcd is
invertible on $H$. Using the primitive row before taking the finite
projection avoids spurious components.

The orbit is in the stated space by \eqref{eq:only}. On any
arithmetic line of the parameters it has first coordinates of degree
at most two and angles of degree at most four. In the split case with
one vector fixed these bounds are one and two. Thus Input 2 applies
in both cases, after the indicated integral change of torus coordinates.

Consider any fixed subbox of positive rescaled volume and any
fixed residue class. Substitute the class first, with a common modulus
in all coordinates, large enough also to fix the periodic arguments
in \eqref{eq:normal}. For a horizontal character nonzero on the last
torus the quartic homogeneous part is nonzero in the degree-two
frequency quotient. Indeed a character can be represented by an
integer array modulo the primitive row in each torus coordinate.
By independence of the $\beta$ classes and \eqref{eq:only}, vanishing
would put every such row in the rational span of $(c_i')$, hence in
its integral span. For a nonzero character trivial on the last
torus, the degree-two homogeneous part is a fixed nonzero rational
multiple of $\sum_i P_i \xi_i$ with $\xi_i$ the degree-one class
specified by its character on the $i$th copy of $Z_j$. At least one $\xi_i$ is
nonzero by independence in the degree-one list. Thus this
polynomial is nonzero by linear independence of the $P_i$, over the vector space of frequency classes.

\paragraph{One scale.}
By uniform approximation it suffices to work with Lipschitz tests.
Suppose that a fixed Lipschitz test exhibits a discrepancy bounded
away from zero along some subsequence. Fix a smaller discrepancy
threshold in Input 2. This gives a finite list
of possible nontrivial horizontal characters. Choose a primitive
integer direction avoiding the zero sets of the preceding nonzero
leading polynomials for all these characters. Indeed in a rational
basis of the finite-dimensional coefficient span, retain one nonzero
component for each polynomial. Their product is nonzero and therefore
cannot vanish at every integer point, by the one-variable root bound
and induction. Divide the chosen point by its gcd using homogeneity. Partition the box into
lines in this direction. There are $O(L^3)$ lines, with a constant
depending on the direction. Those shorter than $\epsilon_0 L$
account for an arbitrarily small proportion for sufficiently small
fixed $\epsilon_0>0$. Some long line must exhibit a fixed discrepancy.
Its leading coefficient is independent of its initial point. The
one-parameter theorem contradicts \eqref{eq:irr} since
$L^4\asymp_d N^2$ and $L^2\asymp_d N$. The list of characters was
fixed before the choice of direction and of $\epsilon_0$.

\paragraph{Unequal scales.}
We detail the split case to avoid any equidistribution assumption
about boxes of unbounded aspect ratio. Write $A=L_2$ and $B=L_1$,
so $B/A\to0$ and $AB=N/d$. The preceding leading polynomials are now
bihomogeneous of bidegree $(a,a)$, where $a=2$ for a character
seeing the last torus and $a=1$ otherwise. Their classes lie in
the degree-$a$ quotient. Choose a pair of primitive directions,
first in the longer vector $(u_-,v_-)$ and second in the shorter
vector $(u_+,v_+)$, avoiding all their zero sets as above.

Slice the longer vector along its chosen direction. A fixed discrepancy
would give a positive proportion of shorter vectors $y$ for which
some line of length $\gg A$ in the longer vector has a fixed discrepancy.
Indeed shorter lines occupy arbitrarily small proportion after
choosing the implied constant small, and the test is bounded.
By Input 2 and pigeonholing, for one common character
and a positive proportion of $y$,
\[
\|R_N(y)\|_{\R/\Z}\ll A^{-a}.
\]
Here $R_N$ is $a!$ times the coefficient of degree $a$ along the
long line. It is independent of the initial point of that line and
has degree at most $a$ in $y$. Its top homogeneous part evaluated
at the second direction is a sequence $\gamma_N$ with nonzero
degree-$a$ class by construction. Slice the short vector along the
second direction. On one line of length comparable with $B$ the
same bound holds for a positive proportion of its integer arguments.

For completeness, the resulting univariate polynomial $R(n)$ has
leading coefficient $\gamma_N$ and satisfies
$\|R(n)\|_{\R/\Z}\ll A^{-a}$ at $\gg B$ points in an interval
of length $O(B)$. Some bounded subinterval contains $a+1$ such
distinct points. Translate to its first point and invert their
integer Vandermonde matrix. For a positive bounded integer $q$,
$qR$ is an integer-coefficient polynomial plus a polynomial $E$
with coefficients $O(A^{-a})$ in the translated variable.
On the entire interval $E$ is $O((B/A)^a)=o(1)$. Hence
$|E(n)|\ll A^{-a}$ at every good point. Interpolating at $a+1$
of these with pairwise separations $\gg B$ gives
\[
\|q\gamma_N\|_{\R/\Z}\ll A^{-a}B^{-a}\ll_d N^{-a},
\]
contradicting \eqref{eq:irr}. The choices of character and bounded
$q$ can be fixed on a further subsequence.

This also proves uniformity across the dyadic scales, since otherwise
one could select an offending scale for each $N$. Approximate the
fixed real region by boxes, keeping boundary errors small by
boundedness. Refining the congruences and integrating over the
four independent $Z_j$ coordinates gives \eqref{eq:limitmodel}.

\subsection{Completion of the transfer argument}
Suppose the left-hand hypothesis of Proposition~\ref{pr:bridge}
holds, with model average $\gamma>0$. Since the four marginals have
$L^2$ densities, the right side of \eqref{eq:limitmodel} tends to
$\gamma$ as $j\to\infty$. Indeed the cost of a single replacement
is bounded by $\|B_{\lambda,j}-B_\lambda\|_2$ times the $L^2$ norm
of the corresponding density. Fix the sample throughout this step.

For every sufficiently large fixed $j$ the limiting sample average
is at least $\gamma/2$. Discard at most a fraction $\gamma/4$ of
the sample as in Section~\ref{sec:spin}, leaving bounded multiplicity
independently of $j$. Since the weights are in $[0,1]$ and the
sample size is comparable with $\wgt(N)$, we get
\[
\liminf_{N\to\infty}
T_N(b_{\lambda_1,j,N},\ldots,b_{\lambda_4,j,N})\gg1
\]
with a constant independent of $j$. Let $j$ tend to infinity
in \eqref{eq:transfer}. This proves the same lower bound for the
original inputs. Repetitions contribute $o(1)$ by
Proposition~\ref{pr:cont}. This proves Proposition~\ref{pr:bridge}
and completes the proposed classification. \hfill$\square$

\end{document}